\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Subexponential-Time Deterministic Pfaffian Recognition}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\Pf}{\operatorname{Pf}}

\allowdisplaybreaks[2]

\title{Subexponential-Time Deterministic Pfaffian Recognition}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{December 12, 2026}

\begin{document}
\maketitle
\begin{abstract}
We give a deterministic algorithm for recognizing Pfaffian graphs in $2^{O(\sqrt{n\log(2n)})}$ bit time and polynomial space, where $n$ is the number of vertices. The algorithm verifies specified orientations, constructs a Pfaffian orientation when one exists, and gives a certificate when the graph has none. Its main output is an orientation-independent list of at most $m+2$ perfect matchings, where $m$ is the number of edges. For any prescribed lexicographic order on perfect matchings, the list contains the first occurrence of each sign for every orientation. The construction combines short descriptions of alternating paths with edge codes obtained from matching entropy. A laminar dual of the perfect matching problem localizes the use of these codes.
\end{abstract}

\noindent {\bf Use of AI}: The author discovered various parts of the proofs using ChatGPT.

\section{Introduction}
\label{sec:intro}

\subsection{Motivation and main result}

A perfect matching is a set of edges that covers each vertex exactly
once. Fix an order of the vertices of a graph $G$ and assign an
independent variable $x_e$ to each edge $e$. An orientation $D$
determines a weighted skew adjacency matrix $K_D(x)$. Its Pfaffian
has one monomial $\prod_{e\in M}x_e$ for each perfect matching $M$,
with coefficient $s_D(M)\in\{-1,1\}$. An orientation is
\emph{Pfaffian} if these coefficients all agree. Changing the vertex
order multiplies every coefficient by the same sign. We regard every
orientation of a graph with no perfect matching as Pfaffian.

When a Pfaffian orientation is available, one numerical Pfaffian
evaluation gives the weighted perfect matching sum up to a common
sign. This is the basis of the classical planar dimer formulas
\cite{TF,kas63,kas}. Edmonds' algorithm finds a perfect matching in
deterministic polynomial time \cite{blossom}. Exact counting is
$\#\mathrm{P}$-complete even for bipartite graphs \cite{valiant}.
A Pfaffian orientation provides a way to count without cancellation
on graphs that admit one.

\emph{Recognition} asks whether $G$ admits a Pfaffian orientation.
\emph{Verification} asks whether a supplied orientation of $G$ is
Pfaffian.

We construct a list of perfect matchings from $G$ and an arbitrary
\emph{priority order}. Such an order specifies the sequence of edge
coordinates and a preferred value $0$ or $1$ for each coordinate.
Two matchings are compared by their incidence vectors. At the
first coordinate on which they differ, the matching with the preferred
value comes first.

\begin{theorem}\label{th:dense}
Given a simple graph $G$ with $n\ge2$ vertices and $m$ edges
and any priority order, a deterministic algorithm constructs a
list of at most $m+2$ perfect matchings in
$2^{O(\sqrt{n\log(2n)})}$ bit time and polynomial space.
For every orientation $D$ and each sign realized by a perfect
matching under $D$, the list contains the earliest matching
of that sign in the specified order.
\end{theorem}

\begin{corollary}\label{cor:recognition}
Within the same deterministic time and space bounds one can verify
a prescribed orientation and decide whether $G$ admits a Pfaffian
orientation. The recognition algorithm constructs such an
orientation when one exists. Otherwise it returns at most $m+2$
perfect matchings for which no orientation gives a common term sign.
\end{corollary}

For verification, compare the signs on the list in the supplied
orientation. For recognition, introduce a bit for each possible
edge reversal and a bit for the common sign. Reversing an edge
changes the sign of exactly the terms that contain it, so requiring
agreement on the list gives a binary linear system. A solution
defines an orientation that is Pfaffian on all of $G$ by
Theorem~\ref{th:dense}. Inconsistency certifies that the listed
matchings alone preclude a Pfaffian orientation.

For example, take the four-cycle with edges $12,13,24,34$ and
order the vertices $1,2,3,4$. Directing each edge toward its larger
endpoint gives
\[
            \Pf K_D(x)=x_{12}x_{34}-x_{13}x_{24}.
\]
The initial orientation fails verification. Reversing $13$ makes
both coefficients positive, so recognition accepts the graph.

\subsection{Prior work and comparison}

\paragraph{General graphs.}
Vazirani and Yannakakis \cite[Theorem 3.1 and Corollary 3.2]{vy}
use a basis of perfect matching incidence vectors over $\mathbb F_2$,
obtainable in polynomial time
by Lov\'asz's matching-lattice algorithm \cite{lovasz}, to construct
a candidate orientation. The graph is Pfaffian exactly when that
candidate is Pfaffian. Their reduction also gives polynomial-size
certificates for non-Pfaffianity. De Carvalho, Lucchesi, and Murty
\cite{clm05} give a related candidate construction and study
equivalence classes of Pfaffian orientations under cut reversal.

Pant and Singh \cite[Theorem 1.1]{ps} give a randomized polynomial-time
verification algorithm and use the candidate reduction to place
recognition in $\mathrm{coRP}$. Relative to a reference perfect
matching, their polynomial over a field of characteristic two has one
monomial $\prod_{e\in M}x_e^2$ per matching $M$ with the opposite
sign. They express the polynomial using principal minors of the
weighted skew matrix.
Their fast test uses a single matrix inverse at nonsingular
evaluation points and accepts at singular points. After finding
a reference matching, a trial uses $O(n^3)$ field operations.
It always accepts a Pfaffian orientation and rejects a non-Pfaffian
one with probability at least $1/2$ \cite[Corollary 3.6]{ps}.
They also characterize a
non-Pfaffian orientation of a matching-covered graph by the existence
of a cut whose reversal makes the digraph strongly connected
\cite[Theorem 1.2]{ps}.
Theorem~\ref{th:dense} gives a deterministic subexponential guarantee
on the same general graph class.

Exact matching counts give a deterministic baseline. For an
orientation $D$ let $N_+$ and $N_-$ count the two term signs.
At unit weights the absolute Pfaffian is $|N_+-N_-|$, so $D$ is
Pfaffian exactly when this equals $N_++N_-$, since
$N_++N_--|N_+-N_-|=2\min\{N_+,N_-\}$. Bj\"orklund's
hafnian algorithm \cite{ryser} computes the total $N_++N_-$ in
$O^*(2^{n/2})$ time and polynomial space, where $O^*$ suppresses
polynomial factors. Applying this test to the candidate of \cite{vy}
gives the same asymptotic bound for recognition. Theorem~\ref{th:dense}
improves on this counting baseline with a
$2^{O(\sqrt{n\log(2n)})}$ time bound and polynomial space.

\paragraph{Restricted classes and structural results.}
Kasteleyn's planar construction \cite{kas63,kas} yields a Pfaffian
orientation and also enables verification by counting. On bipartite
graphs, Little \cite{little} characterizes Pfaffian graphs by excluded
conformal even subdivisions of $K_{3,3}$. In this characterization
each original edge is replaced by an odd-length path, and
conformality means that deleting the subdivision's vertices leaves
a graph with a perfect matching. Robertson, Seymour, and Thomas
\cite{rst} and McCuaig \cite{mccuaig} give deterministic
polynomial-time recognition and structural decompositions of Pfaffian
braces. The brace decomposition is an ingredient of our localization
argument. For graphs supplied with a cellular embedding in an
orientable surface of genus $g$,
the formula of Galluccio and Loebl \cite[Theorem 3.10]{galluccio} evaluates the
matching sum with at most $4^g$ Pfaffians, yielding a deterministic
verification bound of $4^g\operatorname{poly}(n)$ and, via the
candidate reduction, the same bound for recognition.
For every $g\ge1$, Pant and Singh \cite[Theorem 1.1]{psnumber}
exhibit graphs of orientable genus at most $g$ whose matching
polynomial requires at least $(8/3)^g$ signed Pfaffians in any
such linear representation.

Fischer and Little \cite{fischer} characterize Pfaffian near-bipartite
graphs, and Miranda and Lucchesi \cite{miranda} give polynomial-time
recognition for weakly near-bipartite graphs. De Carvalho, Lucchesi,
and Murty \cite{clm12} extend Little's obstruction theorem to solid
matching-covered graphs. Norine and Thomas \cite{nt} give a
polynomial-time algorithm for the factor-critical version, which tests
the graph obtained by adjoining a new vertex adjacent to every original
vertex. They also exhibit infinitely many minimal non-Pfaffian graphs
under the matching-minor relation. For broader background on the
structural theory, see Thomas \cite{thomas} and Lucchesi and Murty
\cite{LM24}.

\paragraph{Related matching and identity tests.}
The bipartite equivalence with even directed cycles
\cite{vy,rst,mccuaig} motivates algebraic tests for shortest even
directed cycles \cite{bhk,chen}. In particular, Chen et al.~\cite{chen}
give an $O(n^\omega)$-operation evaluator for the
odd-permutation polynomial in characteristic two and use it in
randomized shortest-cycle algorithms. Exact Matching asks whether
a red-blue edge coloring admits a perfect matching with exactly a
given number of red edges. Goel \cite{goel} obtains deterministic
$2^{n^{o(1)}}$ time for this problem and for prescribed totals with
polynomially bounded additive weights, using integer identity testing
based on arithmetic permanent lower bounds. The sign predicate
in Pfaffian verification depends on both individual edges and
pairs of edges. With forward edges in the vertex order as the
reference orientation, the sign bit is the parity of the number
of reversed matching edges plus the number of matching edge pairs
with interleaved endpoints. Pant and Singh's polynomial tests
this quadratic parity condition in characteristic two. Our
simultaneous sign witnesses give a hitting set for that family.

\subsection{Contributions}

\begin{enumerate}
\item \emph{Simultaneous sign witnesses.}
      Theorem~\ref{th:dense} generates one list that works for every
      orientation and preserves the earliest matching of each
      attained sign in the prescribed order. Ordinary incidence
      bases underlie the candidate reduction \cite{vy}. Our list
      accounts for the sign coordinate as well as incidence, and
      yields an orientation or a binary inconsistency certificate
      directly. The $m+2$ size bound follows by taking an ordered
      basis of the incidence vectors augmented by a constant
      coordinate and a reference sign bit.
      The algorithmic contribution is constructing a list with the
      first-occurrence property within the stated time and space.
      The edge indicators of its matchings also hit every nonzero
      wrong-sign polynomial of \cite{ps} on the fixed graph,
      simultaneously for all orientations and reference matchings.
      All perfect matchings have the same cardinality, so the
      indicator assignment of one matching makes exactly its own
      matching monomial nonzero in the full expansion.
\item \emph{Alternating path separators with marked matching edges.}
      In a generic skew matrix calculation, each matched edge
      has two transfer columns linking its endpoints to the
      boundary. We bound the size of a separator for alternating
      paths through marked edges by the largest number of marked
      edges whose column pairs are jointly independent. Comparing
      Schur complements bounds this number across an interval of
      weighted alternating reachability. A second argument bounds
      the number of disjoint paths crossing such an interval
      when they alternate against a different matching. These
      results complement the generic rank and unsigned path-matching
      framework of Cunningham and Geelen \cite{cg}.
\item \emph{Short descriptions in dense graphs.}
      We use the pointwise matching-entropy bound of
      \cite{entropy} to design two code tests. When they succeed,
      the global code gives linear total length on every perfect
      matching. The local codes give linear length in the size of
      each small odd set for matchings with at most five uncovered
      vertices. A laminar matching dual and a local replacement
      of its prices transfer these estimates to the alternating
      segments needed to encode the pins. The resulting
      subexponential bound applies to dense graphs as well.
\end{enumerate}

\subsection{Proof strategy}

On a graph with a perfect matching, a weighted matching computation
finds the earliest perfect matching $P_0$ in the priority order.
Fix an orientation with both signs and let $P$ be the earliest
matching whose sign is opposite to that of $P_0$.
A $P$-alternating cycle uses edges of $P$ and edges
outside $P$ in alternation. Flipping it exchanges the two edge sets.
Call the cycle \emph{improving} if the flip produces a matching
earlier than $P$. Each improving flip changes the sign by the choice
of $P$. Flips of two vertex-disjoint cycles multiply their relative
sign changes. If both were improving, the double flip would preserve
the sign of $P$ and still be earlier, since the earliest changed
coordinate belongs to one of the two improving flips. Thus all
improving cycles meet pairwise.

A \emph{pin} requires keeping a particular edge of $P$. A set of
pins makes $P$ the first feasible extension precisely when it meets
every improving cycle. Indeed, the symmetric difference with an
earlier extension contains an improving cycle at its first changed
coordinate. Conversely, an improving cycle that avoids the pins
gives an earlier extension. The proof constructs pins with a short
description. For a scale $L$ the description contains $O(1+n/L)$
records for individual edges or walk headers, and all walk steps
together use $O(L)$ bits.

\begin{enumerate}
\item \emph{Localize the improvements.}
      The laminar dual for the global code lengths is a tree with
      the graph vertices as leaves. The subtrees spanned by the
      improving cycles intersect pairwise, so the subtree Helly
      property gives a common node. With the tree rooted there,
      a terminal rank bound limits which crossings can occur in
      surviving improvements after a small number of pins. A
      second bound excludes visits deep in large branches. The
      resulting branches have at most $L$ vertices and one
      crossing by the base matching. After a further terminal
      separation and contact deletions, we replace prices inside
      these sets. The new dual has depth $O(L)$ and vertex prices
      of magnitude $O(L)$.
\item \emph{Find the remaining pins by weighted searches.}
      Use the induced order of nonbase edges, in which the earliest
      introduced edge decides the comparison with the base. Let
      $e$ be the first edge that can start an improving cycle.
      Deleting its predecessors loses none of the improving cycles.
      Every matching containing $e$ in this restriction is earlier
      than the base. Deleting the endpoints of $e$ therefore gives
      a graph whose inherited orientation is Pfaffian, since
      every perfect matching there extends by $e$ with the same
      sign factor. Pin the base edges incident with the endpoints
      of $e$ so that all surviving improvements lie in this graph.
      When the endpoints of $e$ belong to distinct base edges,
      the restricted base has two uncovered vertices. If further
      pins are needed, we either find an augmentation in the first
      search or move one uncovered vertex before searching from the
      other. The interval separators and bipartite projection bound control
      where the surviving cycles can lie. A four-index Pfaffian
      identity then bounds the cost of a perfect matching in
      the residual graph. The alternating segments needed for the
      pins have short encodings under the new dual.
\item \emph{Enumerate and retain the sign witnesses.}
      The existence proof chooses pins using $P$ and the fixed
      orientation. To find the witnesses deterministically, we
      try every short description using only the codes computed
      from the input and its candidate roots. For every valid set
      of decoded pins, weighted matching finds its earliest
      extension. A failed code test certifies that every orientation
      has both signs in the current priority section. The algorithm
      then splits the section on the next edge coordinate and tries
      the preferred child first. These failures lead to only
      polynomially many visited sections. Greedy binary elimination
      retains the span of the augmented incidence columns through
      each priority threshold as the matchings are generated.
\end{enumerate}

Each walk header or individual edge costs $O(\log(2n))$ bits, so
the number of descriptions is at most
$2^{O((1+n/L)\log(2n)+L)}$. Each decoded description takes
polynomial bit time to process. With $d=\lceil\log_2(2n)\rceil$,
choosing $L=\lceil\sqrt{nd}\rceil$ gives the claimed time bound.
The enumeration streams one description at a time
and stores only the current basis and polynomial-size auxiliary data.

\paragraph{Organization.}
Section~\ref{sec:prelim} reduces recognition to generating sign
witnesses in priority sections. Section~\ref{sec:alternating}
develops the rank separators and weighted searches.
Section~\ref{sec:localization} constructs the edge codes and
localizes improving cycles in the matching dual.
Section~\ref{sec:construction} proves the description bound and
completes the algorithm. Appendix~\ref{sec:geombippriority}
proves the constant bipartite pin bound used in the searches
and supplies its projection to regions with odd groups.
Appendix~\ref{sec:cutoff} gives the explicit enumeration budget.

\section{Sign witnesses and the algorithmic reduction}
\label{sec:prelim}

\subsection{Sign equations and priority order}
\label{sec:signpriority}

All graphs are finite and loopless, and all logarithms are binary.
We allow labelled parallel edges in auxiliary graphs and treat
each label as a separate edge coordinate. A \emph{site} of a
matching consists of a matched edge and its two endpoints.
A \emph{pin} requires retaining an edge of a specified base
matching. Flipping an alternating cycle exchanges its matched
and unmatched edges. For a perfect base matching $P$, the cycle is
\emph{improving} if the flip yields a matching earlier than $P$.
Two parallel edges, exactly one of which is in $P$, form an
alternating cycle of length two.

Fix an ordering of the vertices. For $i<j$, the skew adjacency
entry $K_{ij}$ is the sum of the edge variables for labels directed
from $i$ to $j$ minus the sum for the reverse directions.
The other entries satisfy $K_{ji}=-K_{ij}$ and $K_{ii}=0$.
For a perfect matching $M$, the coefficient of its monomial in
the Pfaffian is the sign of the vertex permutation obtained by
listing each edge as its tail followed by its head. Ordering
the pairs differently preserves the sign, since swapping two
two-element blocks is an even permutation.

Use the reference orientation that directs each edge from the
earlier vertex to the later vertex, and let $c(M)\in\mathbb F_2$
be its sign bit, with $0$ denoting $+1$. To compute $c(M)$,
list the pairs by their smaller endpoints. For pairs $ij,kl$
with $i<j$, $k<l$, and $i<k$, the sequence $(i,j,k,l)$ has
zero inversions between the pairs if $j<k$, one if $k<j<l$,
and two if $l<j$. Thus $c(M)$ is the parity of the number of
pairs with interleaved endpoints. Reversing an edge of $M$
swaps its two entries in the vertex permutation. If
$x\in\mathbb F_2^m$ is the reversal vector of an orientation
relative to the reference orientation, the bit for $M$ is therefore
\[
                  c(M)+x\cdot\chi_M .
\]
Here $\chi_M$ is the incidence vector of $M$. We use the
columns $u_M=(1,\chi_M,c(M))\in\mathbb F_2^{m+2}$.
The empty graph has one perfect matching, with sign $+1$
given by the empty permutation.

\begin{lemma}\label{lem:basis}
From a stream of perfect matchings in any arrival order, one
can retain at most $m+2$ matchings. After every arrival and
for every priority threshold $T$, the retained matchings
at or before $T$ span the same augmented columns as all
matchings seen at or before $T$. Each update takes polynomial
time and space in the size of the graph.
\end{lemma}
\begin{proof}
At each arrival, sort the retained matchings together with
the new matching by priority. Scan this list and keep a column
exactly when it increases the span. This greedy scan preserves
the span at each threshold of its input list. By induction,
before the scan the retained matchings through that threshold
already span all previously seen columns through it. Adding
the new matching to both sets if it is at or before the
threshold gives the invariant for the next scan. The ambient
dimension bounds the retained list by $m+2$.

For any orientation with reversal vector $x$ and each
$b\in\mathbb F_2$, the indicator of sign $(-1)^b$ is the
linear functional $(1+b,x,1)$ on $u_M$. The earliest matching
of that sign among those seen has functional value $1$,
whereas every strictly earlier column has value $0$.
Preserving the spans at the threshold of that matching and
immediately before it forces the matching to be retained.
Thus the same basis preserves the first occurrence of each
sign for every orientation.
\end{proof}

On a list that represents both signs whenever both occur,
recognition reduces to solving
\[
          x\cdot\chi_M+\sigma=c(M)\qquad\text{for every listed }M
\]
over $\mathbb F_2$. Here $\sigma$ is the unknown common sign
bit. A solution gives a common sign on the list and hence
throughout the graph. If the system is inconsistent, track
row combinations during elimination to obtain a sum with
left-hand side zero and right-hand side one. The coefficient
of $\sigma$ makes the number of selected matchings even.
The coefficient of each edge variable makes its multiplicity
even, and the right-hand side makes the product of the
reference signs $-1$. This product has the same value under
every orientation, since each reversal changes an even
number of its factors. A common sign would give product
$+1$. These selected matchings are the claimed certificate.
An empty list gives an empty system, consistent with the
vacuous convention for a graph with no perfect matching.

\begin{lemma}\label{lem:priority}
For any perfect matching $P$, a set of pins from $P$ makes it
the first perfect extension if and only if every improving
$P$-alternating cycle contains at least one pinned edge.
For a fixed orientation, if every perfect matching earlier
than $P$ has sign opposite to $P$, then the improving cycles
are pairwise vertex-intersecting.
\end{lemma}
\begin{proof}
Let $Q$ be an earlier extension of the pins. The symmetric
difference $P\triangle Q$ is a disjoint union of alternating
cycles, none containing a pinned edge. Flipping the component
containing the earliest differing coordinate improves $P$,
since that flip changes the coordinate in the same way as $Q$
and leaves all preceding coordinates fixed. Conversely, an
improving cycle avoiding the pins gives an earlier extension
when flipped.

Under the sign hypothesis, each improving flip has relative
sign $-1$. For two vertex-disjoint cycles their relative
signs multiply, since we may place the vertices of the cycles
in separate blocks followed by the vertices of the unchanged
matching. The double flip is still earlier. Its earliest
changed coordinate belongs to one of the two improving flips
and has the preferred value. Its relative sign would be $+1$,
contrary to the hypothesis.
\end{proof}

\paragraph{Comparisons using the introduced edges.}
For each edge outside $P$, assign the earliest priority among
the edge itself and the edges of $P$ covering its endpoints.
Record whether changing that coordinate from its value in $P$
is preferred. If a perfect matching $Q$ introduces this edge,
all three indicated coordinates change, with any repeated
coordinate counted once. Every removed edge of $P$ is incident
to an introduced edge, so the union of the indicated coordinates
over $Q\setminus P$ is precisely the set of coordinates that
change. Thus $Q$ is earlier than $P$ exactly when the earliest
introduced edge in the induced order has a preferred change.
Edges tied in the induced order refer to the same original
coordinate and have the same status, so ties may be broken
arbitrarily.

\subsection{Processing priority sections}
\label{sec:sections}

A priority section fixes an initial segment of the edge coordinates.
The coordinates fixed to $1$ specify a set $S$ of forced edges,
and those fixed to $0$ specify the forbidden edges. If $S$ is
a matching, delete its endpoints and the remaining forbidden
edges to obtain the residual graph $H$. The map $N\mapsto S\cup N$
is a bijection from perfect matchings of $H$ to matchings in the
section, with inverse given by removal of $S$. If $S$ is not a
matching or $H$ has no perfect matching, the section is empty.
When $H$ has no vertices, the section consists of $S$ alone.

For any orientation of the input graph, take the induced orientation
and vertex order on $H$. Moving the endpoints of $S$ after the
vertices of $H$ contributes a fixed permutation sign. Within
the resulting two blocks, the sign of $S\cup N$ is the product of
the sign of $N$ and the sign of the forced pairs, by the
permutation formula above. Thus the lift multiplies all signs by
one fixed factor for the chosen orientation. All coordinates
outside $H$ are constant throughout the section, so the first
difference between two lifts is the first difference in the
restricted priority order on $H$.

To find the first extension of additional pins, add those edges
to the forced set and perform the same reduction. For each remaining
edge at original priority coordinate $i$, give it weight $2^{m-i}$
if presence is preferred and $-2^{m-i}$ if absence is preferred.
In a comparison, the gain from choosing the preferred value at
the first differing coordinate exceeds the sum of the magnitudes
of all later weights. A maximum-weight perfect matching therefore
gives the first extension, or the weighted matching test reports
infeasibility. The integer weights use at most $m+1$ bits each.

\begin{lemma}\label{lem:sections}
Suppose a local procedure, given a simple residual graph and its
restricted priority order, either supplies a list containing the
first occurrence of each attained sign for every orientation,
or certifies that every orientation has both signs. The procedure
works without an orientation as input and may stream its list.
If it uses polynomial space and time at most $T(n)$ on graphs
of at most $n$ vertices,
then on a simple input with $n$ vertices and $m$ edges one can
construct a list with the same first-occurrence guarantee and at
most $m+2$ matchings in time $\operatorname{poly}(n)(1+T(n))$
and polynomial space.
\end{lemma}
\begin{proof}
Test feasibility when visiting a section. An empty section emits
nothing. If the local procedure supplies a list, emit its lifts
and finish that section. If the local procedure certifies both
signs, split at the next coordinate, which must exist because a
fully specified section contains at most one matching. Process
the preferred child first. Skip its sibling only if the
preferred child's own local call certified both signs. Otherwise,
process the sibling as well. This rule uses the status of the
local call at the preferred child.

Induct on the number of unfixed coordinates. All matchings in the
preferred child precede those in its sibling. If both children
are processed, the lists obtained by induction contain the first
occurrence of each sign in the parent. If the sibling is skipped,
the certificate applies to the restriction of every orientation
to the preferred residual graph. Both signs then occur in the
preferred child after lifting, so its recursive list already
contains both first occurrences in the parent.

Among the visited children of a section that splits, at most one
can split. If the preferred child splits, its sibling is skipped.
If the preferred child finishes at its local call or is empty,
only its sibling can split. Thus the sections that split form one
descending chain, and at most two children are visited per split.
There are at most $2m+1$ visits. Stream the emitted matchings into
the basis of Lemma~\ref{lem:basis}, comparing their lifts in the
original order. The basis preserves the first occurrences, and
the recursion stores only polynomially many bits of section data
and local status in addition to the space for one local call.
\end{proof}

\subsection{The laminar matching dual}
\label{sec:matchingdual}
We use the standard matching algorithms, the Tutte--Berge
formula, and the Gallai--Edmonds decomposition \cite{LP,schrijver}.
Here we give the form of the weighted matching dual used in
the algorithm. Let $G=(V,E)$ have a perfect matching and
$n=|V|\ge2$. For $F\subseteq V$, write $\delta(F)$ for the
edge cut of $F$, and $y(\delta(F))$ for the sum of the
coordinates of $y$ on that cut. For rational edge weights
$w_e$, the maximum-weight perfect matching problem maximizes
$w\cdot y$ over Edmonds' perfect matching polytope
\cite{edmonds}, given by \cite[Theorem 25.1]{schrijver}
\[
  y_e\ge0,\qquad y(\delta(\{i\}))=1\quad(i\in V),\qquad
  y(\delta(F))\ge1\quad(|F|\text{ odd}).
\]
The degree equalities give free dual variables $\lambda_i$.
Write the multiplier of each lower bound on an odd cut
as $-z_F$, with $z_F\ge0$. The dual minimizes $W$ subject
to the edge inequalities.
\begin{equation}\label{eq:upperdual}
 \lambda_i+\lambda_j\ge w_e+\sum_{F:e\in\delta(F)}z_F
 \quad(e=ij\in E),\qquad
 W=\sum_i\lambda_i-\sum_F z_F.
\end{equation}
For any perfect matching $P$, summing the edge slacks gives
\[
 \begin{aligned}
 W-w(P)
 &=\sum_{e=ij\in P}
   \left(\lambda_i+\lambda_j-w_e-\sum_{F:e\in\delta(F)}z_F\right)\\
 &\quad+\sum_F z_F\bigl(|P\cap\delta(F)|-1\bigr).
 \end{aligned}
\]
Both sums are nonnegative, since an odd set is crossed by
at least one edge of a perfect matching. Hence every optimal
matching is tight on every matched edge and crosses each
positive cut exactly once when paired with an optimal dual.

\paragraph{Computing an optimal laminar dual.}
Use Edmonds' primal--dual algorithm for minimum-weight perfect
matching in the form of \cite[Sections 26.1--26.2]{schrijver}.
On nonnegative costs $a_e$, it returns an optimal matching
and prices $\pi(F)$ on a laminar family $\Omega$ of odd sets
containing all singletons. Laminarity means that two sets
are disjoint or one contains the other. The prices satisfy
\[
 \pi(F)\ge0\quad(|F|\ge3),\qquad
 \sum_{F\in\Omega:e\in\delta(F)}\pi(F)\le a_e,\qquad
 \sum_{F\in\Omega}\pi(F)=\min_P a(P).
\]
Take $C=\max_{e\in E}w_e$ and $a_e=C-w_e$. In a parallel
class it suffices to retain one edge of largest weight for
this computation, since it has the smallest cost and all
labels in the class cross the same cuts. Put
\[
 \lambda_i=C/2-\pi(\{i\}),\qquad
 z_F=\pi(F)\quad(F\in\Omega,\ |F|\ge3)
\]
and set all other $z_F$ to zero. The minimum-cost dual
inequalities then give \eqref{eq:upperdual} for every
original edge. The objective is
$nC/2-\min_P a(P)=\max_P w(P)$, since every perfect
matching has $n/2$ edges. This yields the required optimal
laminar dual. To implement the algorithm on rational weights,
clear denominators using their product, whose bit length is
bounded by the sum of their bit lengths. The cited algorithm has
polynomially many iterations, with price updates using sums, differences and
halving. Thus the denominators after scaling have at most
polynomially many binary digits, and polynomially many such
operations also give polynomial bit lengths for the numerators.
Scaling back, and forming the $\lambda_i$ above, preserve
polynomial bit complexity.

\paragraph{Tree representation.}
Include $V$, all singletons, and the sets with $z_F>0$ in
an inclusion tree. Join each proper set to its smallest
strict superset in this family by an edge of length $z_F$
for a positively priced set and zero otherwise. The singleton
leaves represent the vertices of $G$. The path between leaves
$i$ and $j$ uses the edge for $F$ exactly when $ij\in\delta(F)$.
Its length is therefore the cut sum in \eqref{eq:upperdual}.
After rerooting at any internal node, use the leaf set on the
side away from the root for each priced edge. Both sides of
a positive cut are odd because $n$ is even. The cut sum and
the objective keep the same values. For $n\ge4$ we suppress
any degree-two internal node by replacing its two incident
edges by one edge of their combined length. The two edges
induce the same leaf bipartition, so suppression preserves
all distances and the objective. This lets us index the
positive prices by distinct branch sets at every root.

\section{Alternating path separators and weighted searches}
\label{sec:alternating}

We first bound the number of pins needed to prevent alternating
paths from traversing specified matched edges. We then apply the
bound across intervals of an alternating search. When a family of
improving cycles stays inside a search region, we use the constant
pin bound for bipartite projections proved in
Appendix~\ref{sec:geombippriority}. The generic ranks in these
arguments bound the size of pin descriptions. The algorithm in
Section~\ref{sec:construction} enumerates those descriptions
using the precomputed codes.

\subsection{A separator from paired column rank}
\label{sec:algwideschur}

Let $X$ be the vertices covered by a matching $M$, and let $Y$
be a disjoint set of terminals. Restrict the graph to $X\cup Y$
and discard edges within $Y$. We consider simple $M$-alternating
paths with distinct ends in $Y$, interiors in $X$, and first and
last edges outside $M$. A visit to a site on such a path uses
its matched edge. A path avoids a selected site if it avoids
both vertices of the site. In the cycle applications, pinning
the matched edge excludes that site from every surviving flip.
Work over the rational function field over
$\mathbb Q$ in one indeterminate per edge label, and let $K$ be
the skew adjacency matrix. The Pfaffian monomial of $M$ makes
$K[X,X]$ invertible. Write $V=K[Y,X]K[X,X]^{-1}$, with column
$v_x$ for $x\in X$. For $y\in Y$ let $v_y$ be the corresponding
coordinate vector in the same space.

\begin{theorem}\label{th:algwideschur}
Let $U$ be a collection of sites of $M$, and let $k$ be the
largest size of a subcollection for which the two columns from
each site are jointly linearly independent. One can meet every
path of the specified kind visiting a site of $U$ by selecting
at most $6k$ objects, each a site of $M$ or a terminal in $Y$.
\end{theorem}

\begin{proof}
\textit{A separator for a column span.} For $A\subseteq X$, put
$L=\langle v_x:x\in A\rangle$, $r=\dim L$ and
$R=\{z:v_z\notin L\}$. Let $N$ consist of the vertices in
$X\setminus R$ having a neighbor in $R$. Call a component of
the induced graph on $R$ \emph{private} if it contains no
terminal. Each private component has odd order, and its vectors
span one dimension modulo $L$. If there are $o$ such components,
\[
                    r=|Y\setminus R|+|N|-o. \tag{3.1}\label{eq:rank-support}
\]

To prove the formula, multiply $D=K[(X\setminus A)\cup Y,X]$
on the right by $K[X,X]^{-1}$. The rows indexed by $X\setminus A$
become coordinate rows. Modulo those rows, the terminal rows
have rank $r$, so $\operatorname{rank}D=|X|-|A|+r$.
A left null vector of $D$ corresponds to a linear form $\phi$
annihilating $L$, with coordinates $\phi(v_y)$ on $Y$ and
$-\phi(v_x)$ on $X\setminus A$. Consequently all left null
vectors are supported in $R$, and some left null vector $u$
is nonzero at every vertex of $R$ because the field is infinite.
Every row outside $R$ contributes one to the rank in addition
to the rank of the rows indexed by $R$.

Differentiating $u^{\mathsf T}D=0$ with respect to an edge
variable shows that $u^{\mathsf T}(\partial D)$ belongs to
the row space of $D[R,X]$, because $\partial u$ is supported
in $R$. Up to sign this vector is $u_i e_j-u_j e_i$ for an
edge $ij$ inside $R$, with $e_y=0$ for terminals. For an edge
from $R$ to $j\in N$ the vector is a nonzero multiple of $e_j$.
In a component meeting $Y$, propagation along its edges from
a terminal therefore gives all its coordinate rows indexed by
$X$. In a private component $F$, the internal edge vectors
span $|F|-1$ dimensions because their common annihilator
consists of the multiples of $u|_F$. Indeed the coordinate
ratios with $u|_F$ must be constant along edges of $F$.

The projection of the rows of $D[R,X]$ to the columns of $F$
is the row space of $K[F,F]$. It has dimension $|F|-1$ by the
edge-vector lower bound and the null vector $u|_F$. Skew
symmetry makes this rank even, so $|F|$ is odd. For every
left null vector of $D$, its restriction to $F$ lies in the
same one-dimensional kernel. Dualizing in the quotient by $L$
shows that the vectors of $F$ span one line there.
Since the support of $D[R,X]$ on the column side is contained
in $N\cup(X\cap R)$, these component ranks give
$\operatorname{rank}D[R,X]=|N|+|X\cap R|-o$. Adding the
rows outside $R$ and comparing with $|X|-|A|+r$ gives
\eqref{eq:rank-support}.

Each private component has a matched edge leaving it by
oddness. Designate one such edge per component, and call its
endpoint in $N$ the designated boundary vertex. These
vertices are distinct because $M$ is a matching. Pin the
sites of all other vertices of $N$, which we call paid, and
exclude the terminals in $Y\setminus R$. By
\eqref{eq:rank-support} this costs at most $r$. Let $R_*$
be the union of the components of $R$
meeting $Y$. A surviving path starts in $R_*$. If it leaves
$R_*$, the first vertex outside must be a designated boundary
vertex, and it must arrive on an edge outside $M$ because the
mate of this vertex is in a private component. The next step
uses the designated matched edge into that component. The path
can leave it only by an edge outside $M$ to another designated
boundary vertex. The other matched exits meet paid vertices,
and simplicity excludes reusing the entry edge. The same
argument repeats at each subsequent exit, so the path cannot
return to $R_*$ or end at a terminal. Every surviving path
thus stays in $R_*$.

\textit{Separating the marked sites.}
Take $A$ to be the endpoints of an inclusion-maximal
collection of sites in $U$ whose columns are jointly
independent, so $r\le2k$. Partition $R$ into classes $C_i$
according to the line $c_i$ spanned by the nonzero vector
$\bar v_z=v_z\bmod L$. Any marked site wholly in $R_*$
has both endpoints in one class, since two independent
quotient columns would extend the collection. Consider only
classes containing such a site. Enlarging $A$ by one endpoint of
this site increases the rank by one, replaces $R$ by
$R_i=R\setminus C_i$, and gives \eqref{eq:rank-support} for $R_i$ as well.

We set aside two types of exceptional classes. First set aside
$i$ if some paid vertex has all its neighbors in $R$ belonging
to $C_i$. Each paid vertex accounts for at most one such line.
Second, for each paid vertex whose mate $x$ lies in $R_*$, set
aside every $i$ for which $x$ belongs to a private component of
$R_i$. The lines set aside for this one $x$ span at most two
dimensions. To see this, fix a path from $x$ to $Y$ in $R_*$.
It meets every such class. Let $C_a$ be the first among them
encountered, omitting the argument if none exist. For every
other such $i$, the first vertex in $C_a$ and $x$ belong to
the same private component in $R_i$. Their vectors become
proportional modulo $c_i$ in the quotient by $L$. Since
$x\notin C_a$, the vectors were independent before this
last quotient. Thus $c_i\subseteq\langle\bar v_x,c_a\rangle$.

For a paid vertex contributing to both exceptions the first line
is the line of its mate $x$, so the two exceptions together
span at most two dimensions per paid vertex. Enlarge $A$ by
all the vertices of $X$ in exceptional classes. This raises
the rank to at most $r+2r$, since there are at most $r$ paid
vertices. Use the separator for this enlarged column set.
Its support is contained in $R$ and excludes all exceptional
classes. Each of its components meeting $Y$ is contained in
$R_*$, so every surviving path stays in $R_*$ and avoids the
exceptional classes. The class and boundary notation below
continues to refer to the original $A$.

For a nonexceptional class $C_i$, let $b_i$ count the
vertices of $N$ losing all neighbors in $R$ upon deleting
$C_i$. Let $o_i$ count the old private components in $C_i$.
Every old private component lies wholly in a class. None
of the $b_i$ vertices is paid, since that would make $C_i$
exceptional by the first rule. Each is therefore matched
into a distinct old private component in $C_i$, so $b_i\le o_i$.
Let $g_i$ count the new private components
in $R_i$ that lie in $R_*$. Finally let $D_i$ consist of
the terminals in $C_i$ and those vertices of $X\cap C_i$
with a neighbor in $R_i$. Upon removing $C_i$, the excluded
terminals and boundary set together gain $|D_i|$ vertices and
lose $b_i$ vertices. The private component count changes by
$g_i-o_i$. The rank increases by one, so subtracting
\eqref{eq:rank-support} for the two supports gives
\[
             |D_i|-g_i=1+b_i-o_i\le1. \tag{3.2}\label{eq:class-boundary}
\]
Each of the $g_i$ new private components is odd and must
send a matched edge to $C_i$ or to $N$. A matched exit to
$N$ would end at a paid vertex, since its mate lies in $R_*$,
making the class exceptional by the second rule. Thus designate one
distinct vertex of $D_i$ matched into each new private
component.

A path through a marked site in $C_i$ uses the matched edge
of that site. Follow the path from either end up to that edge.
A prefix starting in $C_i$ already visits an undesignated
vertex of $D_i$, its terminal. Otherwise the first entrance
into $C_i$ is at a vertex of $D_i$. If this vertex is
designated, its mate is in a new private component. Thus the
entrance is outside $M$ and must be followed by the matched
edge into that component. From there an exit to a designated
vertex must again use an edge outside $M$. Indeed any
designated vertex with a matched edge into this component is
the one used at entry. The component contains no terminal
and has no neighbor in $R_i$ outside itself. Until the prefix
encounters an undesignated vertex of $D_i$, this argument
repeats, so it cannot reach the marked matched edge within
$C_i$. The two prefixes are vertex-disjoint because the path
is simple. They therefore require two distinct undesignated
vertices of $D_i$, contrary to \eqref{eq:class-boundary}.
The total number of selected sites and terminals is at most
$3r\le6k$.
\end{proof}

\subsection{Weighted search intervals}
\label{sec:window}

Let $J$ have a matching $M$ exposing exactly two vertices,
$s$ and $a$. Give each site of $M$ a positive integer weight
$b_e$ and let $U=\sum_{e\in M} b_e$. An \emph{even witness}
is a simple $M$-alternating path from $s$ that starts outside
$M$ and ends with a matched edge, or the trivial path at $s$.
An \emph{augmentation} is a simple $M$-augmenting path from
$s$ to $a$. The cost of either path is the sum of the weights
of the matched edges it traverses.

For $p\ge0$ let $X_p$ consist of $s$ and both vertices of
every site for which either endpoint has an even witness of
cost at most $p$. Let $X_p=\varnothing$ for $p<0$, and write
$X_p^*=X_p\setminus\{s\}$ for all $p$. Every prefix ending
with a matched edge is an even witness. If a witness first
enters a union of whole sites, its entry edge is outside $M$
and the site's matched edge comes next. In particular each
site traversed by a witness of cost at most $p$ lies in $X_p^*$.

\begin{lemma}\label{lem:varshift}
Let $p\ge0$ and $t\ge1$ be integers. Let $X$ be a union of
$M$-sites containing $X_{p+t}^*$ and let $Y=V(M)\setminus X$.
Write $V=K[Y,X]K[X,X]^{-1}$ for the generic skew adjacency
matrix $K$ on the covered vertices. Suppose $Z$ is a set
of disjoint edges of $J[X]$, each meeting $X_p^*$, for
which the $2|Z|$ columns of $V$ at their endpoints are
independent. Then $|Z|\le4U/t$.
\end{lemma}
\begin{proof}
Give the labels in $Z$ independent new variables in a second
copy of the interior matrix. Let $B$ and $B'$ be the two
Schur complements on $Y$ with zero boundary corner, using
the same transfer blocks. Multiply the old and new variables
of each label outside $M$ by $z^{b_i+b_j}$, where $b_i,b_j$
are the weights of the sites containing its endpoints. For a
matched label use exponent zero. This is an invertible
rescaling over the field enlarged by $z$, so it preserves
generic ranks. Both interior Pfaffians have order zero in
$z$, since only the base matching contributes at exponent zero.

For distinct $y,y'\in Y$, the corresponding Schur entry is,
up to a sign fixed by the index order, the Pfaffian on
$X\cup\{y,y'\}$ divided by the Pfaffian on $X$. This follows
by eliminating the interior block by congruence and using the
Pfaffian of the remaining $2\times2$ skew block. In the
numerator of $(B-B')_{yy'}$ after clearing these denominators,
each term is a pair of matchings $A$ on $X\cup\{y,y'\}$ and
$D$ on $X$, using one copy for each matching. Let $C$ be
the component of $y$ in $A\cup D\cup M[X]$. It contains
$y'$ along the alternating path of $A$ against $M[X]$.
If $C$ misses $X_p^*$, no label used on $C$ has changed.
Keep both matchings on $C$, exchange their restrictions off
$C$, and switch the copies used by $A$ and $D$. The resulting
term is in the other product and has the same monomial.
Putting the vertices of $C$ first in each Pfaffian order
shows that the product of signs is unchanged: the signs of
the two exterior matchings are exchanged, while the interior
signs and index permutations stay fixed. The union defining
$C$ is unchanged, so this pairs the terms by an involution.

Every remaining term has a site of $X_p^*$ in $C$. Take a
witness of cost at most $p$ to that site and stop at the first
vertex in $C$. It enters on an edge outside $M$, and the
contact is in $X$ because all its visited sites lie in $X_p^*$.
Within $C$, the symmetric differences of $A$ and $D$ with
$M[X]$ supply alternating cycles and the boundary path from
$y$ to $y'$. After contracting the sites, their union connects
the contact site to that boundary path. Choose a shortest
chain of these cycles and the boundary path, with consecutive
members sharing a site, starting at a cycle through the
contact site or at the boundary path itself. Nonconsecutive
members share no site. Start each segment along the matched
edge at the contact, and switch to the next member at the
first encountered vertex in a site of that member. This
arrival is outside $M$, so alternation continues across the
junction. Each earlier segment stops at its first contact
with the next member, so the resulting traversal is simple.
The prefix from $s$ also stays disjoint from the traversal
until its first contact with $C$.

On the boundary path continue to the terminal reached in
this direction, and append that terminal's matched edge.
Neither vertex of its site was visited earlier, since all
covered vertices before that terminal are in $X$.
Every site used by the continuation, including the terminal
site, is incident with a nonmatching label of $A$ or $D$,
so its weight is counted in the exponent of the term.
If that exponent were at most $t$, we would obtain an even
witness of cost at most $p+t$ to a site of $Y$, contrary to
$X\supseteq X_{p+t}^*$. Thus the numerator, and hence the
Schur entry difference, has order greater than $t$.

For a nonzero $r$-minor of $B-B'$, take the block determinant
with the two interior copies on its diagonal, the indicated
boundary rows and columns, and zero boundary corner. Put
opposite signs on the two boundary-to-interior transfer
blocks, so the Schur complement is the chosen submatrix
of $B-B'$. Its determinant multiplied by the two interior
determinants is the numerator determinant. The interior
determinants have order zero. In the numerator every physical
vertex occurs at most twice on each index side, and the
exponent paid by an entry is at most the sum of its two
endpoint site weights. A site has two vertices, so the
degree in $z$ is at most $8U$. The order is at least $rt$
by the entrywise bound, giving $rt\le8U$.

For the rank lower bound, work before rescaling and replace
each new variable on $Z$ by its old value plus the same
increment $\epsilon$. The coefficient of $\epsilon$ in the
difference of Schur matrices is, up to sign,
\[
                 V_Z J_Z V_Z^{\mathsf T},
\]
where $V_Z$ contains the selected columns and $J_Z$ is the
direct sum of the invertible $2\times2$ skew matrices for
the changed labels. The identity follows by differentiating
$K_X^{-1}$ as $-K_X^{-1}(\partial K_X)K_X^{-1}$, where
$K_X=K[X,X]$, and using skew
symmetry. Since $V_Z$ has independent columns, $V_Z^{\mathsf T}$
is surjective onto the selected coordinate space, and this
coefficient has rank $2|Z|$. The constant matrix in
the difference is zero, so a nonzero minor of the coefficient
gives a nonzero minor of the difference. The upper bound
on $r$ proves the result.
\end{proof}

\begin{lemma}\label{lem:weightedgap}
For $q=p+S$, where $p\ge0$ and $S\ge8$ are integers, let
$R$ be any matching of $J$ with $h$ holes. At most
$60U/S+4h+10$ vertex-disjoint simple $R$-alternating paths
can have both endpoints outside $X_q$ and visit $X_p$.
The paths can begin or end with either type of edge.
\end{lemma}
\begin{proof}
On $X_q^*$ superpose the restrictions of $M$ and $R$,
counting common edges twice. Every path component begins
and ends with an edge of $M$. Its ends are holes of $R$
or vertices whose $R$-mates lie outside $X_q^*$, which we
call exits. Remove a path component if it has two exits
to covered vertices outside $X_q^*$, its interior site weight
is at most $S/4$, and the site at each exterior end weighs
at most $S/4$.

Put $t=\lfloor S/2\rfloor$. No removed path contains a site
of $X_{p+t}^*$. Otherwise take a witness of cost at most $p+t$
to such a site, stopping at its first vertex on the path
component. The witness cannot have visited either exterior
site, since both are outside $X_q^*$, and it arrives at the
component outside $M$. Follow the component starting along
the matched edge to one exit, take its $R$-edge to the outside,
and append the matched edge of that exterior site. The exit
edge is outside $M$. This is a simple even witness of cost
at most $p+t+S/4+S/4\le q$, contradicting the exterior site.

Let $X$ be the surviving union of whole $M$-sites, so
$X\supseteq X_{p+t}^*$. Let $D$ be the vertices uncovered
by $R[X]$, $X'=X\setminus D$, and $Y=V(M)\setminus X$.
The defects in $D$ occur only at ends of retained path
components, since whole components were removed. There
are at most $4U/S$ components of interior weight greater
than $S/4$. There are at most $4U/S$ exterior sites
weighing more than $S/4$, each incident with at most two
exit edges. Paths having a hole of $R$ or an exit edge
to $s$ or $a$ account for at most $h+2$ others. Each
retained path contributes at most two defects, giving
$|D|\le24U/S+2h+4$.
Discard the paths in the given collection that meet $D$
or either of the two holes of $M$. Every remaining path
has a subpath between successive visits to $Y$ with a
vertex of $X_p^*\subseteq X'$ in its interior. Both end
edges lie outside $R$ because $R$ pairs each vertex of $X'$
with another vertex of $X'$. In particular the subpath
contains an edge of $R[X']$ incident with the visited vertex.

For the selected $R$-edge on each subpath, the corresponding
column pairs in $V'=K[Y,X']K[X',X']^{-1}$ are jointly
independent. To see this, specialize to the internal
matching $R[X']$ and the selected subpaths, which are
vertex-disjoint. On each path the two columns see distinct
terminal rows with nonzero entries. In the vertex order
$x_1,\ldots,x_{2d}$ of the interior of the subpath, the
row from the first terminal is a nonzero multiple of row
$x_1$ of the inverse interior block, and the row from the
other terminal is a multiple of row $x_{2d}$. The Pfaffian
cofactor for row $x_1$ and column $x_i$ is nonzero exactly
when $i$ is even, since deleting $x_1,x_i$ then leaves
two even intervals of the path. The cofactor for row
$x_{2d}$ is nonzero exactly when $i$ is odd. Hence the
two columns of any interior matched edge are independent
on those two terminal rows. Other matched pairs contribute
invertible blocks, and the disjoint subpaths use disjoint
rows in this specialization.

With $V$ defined on $X$ as in Lemma~\ref{lem:varshift},
restrict $V K[X,X]=K[Y,X]$ to the columns of $X'$ to obtain
\[
       V'-V[:,X']=V[:,D]K[D,X']K[X',X']^{-1}.
\]
The difference has rank at most $|D|$, so $\ell$ selected
pairs have rank at least $2\ell-|D|$ in $V$. A column
basis omits at most $|D|$ columns and thus contains at
least $\ell-|D|$ whole pairs. Lemma~\ref{lem:varshift}
bounds their number by $4U/t$. Restoring at most $|D|+2$
discarded paths gives $4U/t+2|D|+2\le60U/S+4h+10$,
using $t\ge S/3$.
\end{proof}

\begin{samepage}
\subsection{Confinement and cost propagation}

\begin{lemma}\label{lem:geominside}
Let $P$ be an original perfect base with a prescribed priority
order and orientation. Consider a family of pairwise
vertex-intersecting improving cycles on sites common to $M$
and $P$. Suppose every earlier matching obtained by changing
only common sites has sign opposite to $P$. If the family is
contained in $X_r^*$ for $r\ge0$ and $S\ge1$, then
$O(1+U/S)$ pins suffice to meet every cycle in the family
or confine the cycles avoiding the pins to one connected
subgraph. Each vertex of this subgraph has an even witness
from $s$ of cost at most $r+S$. The constant depends only
on the absolute bipartite pin bound.
\end{lemma}
\end{samepage}
\begin{proof}
Let $H$ be the vertices of $X_r^*$ without an even witness
of cost at most $r+S$, and let $T$ be their mates in $M$.
Every site in $X_r^*$ has an endpoint with a witness of
cost at most $r$. Thus it contains at most one vertex of
$H$, and each vertex of $T$ has a witness of cost at most $r$.
The restriction $M'$ to $J[X_r^*\setminus H]$ exposes
exactly $T$.

Consider an $M'$-augmenting path between two holes in $T$.
Take a witness of cost at most $r$ to one end and use its
prefix up to the first vertex on the augmenting path.
If the contact is internal to the augmenting path, its
$M'$-mate is on that path and the arrival is outside $M$,
so begin the continuation with the matched edge. If the
contact is at an end, stop there after a nonmatching
arrival, or take the first edge of the augmenting path
after a matching arrival. In each case one reaches an
end in $T$ on an edge outside $M$. Append its matched
edge to its mate in $H$. This mate is outside the
continuation. A visit to it in the witness prefix would
have used the same site, contrary to the first-contact
rule or the nonmatching arrival at this end. The resulting
even witness is simple. If the weight of the original
sites on the augmenting path were at most $S$, the
witness would cost at most $r+S$, contradicting the
definition of $H$.

The symmetric difference with a maximum matching contains
at least $d$ disjoint augmenting paths for $M'$, where $d$
is the difference of the cardinalities. These paths use
disjoint original sites, since every whole site used on a
path is traversed by its matched edge and every split site
has only one remaining vertex. Hence $d\le U/S$.

At most $2d$ deletions of original sites suffice to make
the surviving restriction maximum. Choose a set $B$ for
which the Tutte--Berge upper bound on matching cardinality
is attained. Keep the upper bound
\[
   |B_{\mathrm{rem}}|+
   \sum_Q\left\lfloor |Q_{\mathrm{rem}}|/2\right\rfloor
\]
through the deletions, where $Q$ ranges over the original
components off $B$ and the subscript denotes their remaining
vertices. The bound holds since every edge either meets
$B_{\mathrm{rem}}$ or stays in a single original component.
If a vertex of $B_{\mathrm{rem}}$ is uncovered, delete its
site. If an edge of the surviving matching lies inside
$B_{\mathrm{rem}}$, delete its site. In the first case the
bound drops by one and the matching size is unchanged.
In the second the bound drops by two and the matching size
drops by one.

In the remaining case all vertices of $B_{\mathrm{rem}}$
are matched to components. If there is a positive gap
between the bound and the surviving matching size, some
$Q_{\mathrm{rem}}$ has fewer than $\lfloor |Q_{\mathrm{rem}}|/2\rfloor$
internal matched edges. Among vertices outside those edges,
choose one when $|Q_{\mathrm{rem}}|$ is even and two when
it is odd. There are at least two choices in the even case
and at least three in the odd case. Deleting the chosen
sites drops the floor term for $Q_{\mathrm{rem}}$ by one.
Each lost matching edge also deletes its endpoint in
$B_{\mathrm{rem}}$. The gap therefore drops by at least
one. Starting from gap $d$, this uses at most $2d$ site
deletions. To exclude these sites from the cycle family,
pin each deleted site common to $M$ and $P$. The family
already avoids all other deleted sites.

Apply the Gallai--Edmonds decomposition $D,A,C$ to the
residual graph outside $H$, with the surviving maximum
matching. Each component of $D$ is odd. Each vertex of
$A$ is matched into a different component of $D$, and
each of the other components contains one hole in the
remaining part of $T$. Restore the vertices of $H$ whose
sites were kept, writing $H_0$ for this restored set.
Restore their matched edges to the holes in $T$ as well.
The restored matching covers the region, and there is one
vertex in $A\cup H_0$ per odd component of $D$.
The odd components have no edges to one another or to $C$.
In any perfect matching of the restored graph, each odd
component needs an edge to $A\cup H_0$. Counting those
vertices forces exactly one such contact per component,
so vertices of $C$ are matched within $C$.

In comparing matchings of the restored region, freeze the
sites of $M$ outside the common set. A flip respecting
these constraints changes only original common sites, and
it lifts by $P$ elsewhere. Priorities and relative signs
are therefore those of the original problem. A surviving
cycle that meets $C$ lies in one component of $J[C]$, since
both the base and the flipped matching use only internal
edges there. If one such cycle exists, all surviving cycles
lie in that component by pairwise intersection.

Otherwise consider the odd components and their contacts.
If there is an improving flip internal to one component
and respecting the frozen sites and pins, pin its sole
base contact if it is not already frozen. Any surviving
improving cycle meets this internal cycle by
Lemma~\ref{lem:priority}. With the contact fixed, a cycle
meeting the component stays inside it. Both types of
confining component belong to $X_r^*\setminus H$, and their
vertices have the claimed witnesses in the original search
graph. If there is no allowed internal improving cycle,
the contact structure gives the hypotheses of
Lemma~\ref{lem:oddpriority}, with $A\cup H_0$ as its
single vertices and the frozen sites as
pins. The lemma supplies a constant number of additional
pins meeting the family.
\end{proof}

\begin{lemma}\label{lem:choice}
Suppose $J$ has a perfect matching. Use the common-site and
sign hypotheses of Lemma~\ref{lem:geominside}, and take an
integer scale $S\ge8$ at least as large as every site weight.
There are $O(1+U/S)$ pins with the following guarantee. Either
they meet the family, or all surviving cycles avoid $Z$,
where $Z=X_j$ for some $j\ge0$ or $Z=\varnothing$. In the
second outcome one obtains either an augmentation or a
connected subgraph containing the surviving cycles, with
an even witness to each vertex of the subgraph.
For $Z=X_j$ put $D=X_{j-S}$, and for
$Z=\varnothing$ put $D=\varnothing$. Each path thus obtained
has a suffix of site weight at most $7S$ containing every
edge of the path with an endpoint outside $D$. The suffix
can include the last matched edge whenever the path has one.
\end{lemma}
\begin{proof}
Let $a_0$ be the minimum augmentation cost. An augmentation
exists because $J$ has a perfect matching. For each
$p=0,S,2S,\ldots$ with $p+2S<a_0$, consider both intervals
$[p,p+S]$ and $[p+S,p+2S]$. In an interval $[i,j']$ use
$X_{j'}^*$ as the interior and take its complement among
the covered vertices as terminals. Mark the sites of $X_i^*$.
Lemma~\ref{lem:varshift} bounds the maximum number of
independent marked pairs by $4U/S$. Applying
Theorem~\ref{th:algwideschur} gives at most $24U/S$ pins
for this interval, using the site of a terminal whenever
the separator selects that terminal. A cycle visiting
$X_i$ and the exterior of $X_{j'}$ would contain a segment
through a marked site between distinct terminals with
interior in $X_{j'}^*$. Indeed the cycle uses the matched
edge of each site it visits, and neither hole belongs to
the cycle. The separator hits this segment.

If the cycles surviving the two separators at level $p$
all avoid $X_p$, call this an outside choice. Otherwise
some survivor meeting $X_p$ is contained in $X_{p+S}$ by
the first separator. Every other survivor meets it by
pairwise intersection, so the second separator confines
the whole surviving family to $X_{p+2S}^*$. Apply
Lemma~\ref{lem:geominside} at $r=p+2S$. This either meets
the family or gives an inside choice whose witnesses
cost at most $p+3S$.

Form the choices for each level using the family at the
start of the search. If one choice meets the family, use
its pins. Otherwise use the first inside choice and, if
there is one, the last outside choice preceding it. If
there is no inside choice, use an augmentation of cost
$a_0$ and use just the last outside choice if any. Thus
we impose at most two sets of pins. Take $Z=X_j$ at the
last selected outside level $j$, or $Z=\varnothing$ if
none was selected. With a selected outside level, the
inside level is $j+S$ if present, and if no inside level
occurs then $a_0\le j+3S$ by maximality of $j$. In either
case the path cost is at most $j+4S$. With no outside
level it is at most $3S$, since an inside choice is then
at level zero or there are no tested levels.

If $Z=X_j$ and $j\ge S$, take the longest prefix ending
at $s$ or just after a matched edge with cumulative cost
at most $j-S$. All vertices of this prefix belong to
$D$ by the even-witness property. If another matched edge
follows, the prefix cost is greater than $j-2S$, since a
single site weighs at most $S$. The remaining suffix has
site weight at most $6S$ and contains all edges with an
endpoint outside $D$. If no matched edge follows, the
suffix consists of at most the last edge to $a$. In that
case include the preceding matched edge if there is one,
so the site weight increases by at most $S$. When $j<S$
or no outside level is selected, take the whole path,
whose cost is at most $5S$. This proves the suffix claim.
\end{proof}

\begin{lemma}\label{lem:pivot}
Let $J$ have a perfect matching, with nonnegative integer
edge costs at most $t$. Write $k$ for the minimum perfect
matching cost and $q(x,y)$ for the minimum perfect matching
cost after deleting distinct vertices $x,y$, using $+\infty$
if the remaining graph has no perfect matching. Suppose
$a\notin W$, $J[W]$ is connected, and $q(a,w)\le t$ for every
$w\in W$. Then $q(x,y)\ge k-3t$ for distinct $x,y\in W$.
\end{lemma}
\begin{proof}
Assign to each label $e$ the monomial
$x_e z^{\operatorname{cost}(e)}$ in the skew adjacency
matrix, with independent $x_e$. Let $P_I$ be the Pfaffian
after deleting the index set $I$. Its order in $z$ is the
minimum cost of a perfect matching on the remaining
vertices because terms for distinct matchings have
distinct monomials in the $x_e$. The zero Pfaffian has
order $+\infty$.

For distinct $a,x,y,w$, the four-index Pfaffian identity
expresses $P_{\{x,y\}}P_{\{a,w\}}$ as a sum, with signs
depending on the index order, of
\[
 P_{\{x,w\}}P_{\{a,y\}},\qquad
 P_{\{y,w\}}P_{\{a,x\}},\qquad
 P_{\varnothing}P_{\{a,x,y,w\}} .
\]
For a generic skew matrix this follows by eliminating the
complement of the four vertices by congruence, expanding the
Pfaffian of the resulting $4\times4$ block, and clearing
the denominators. Since the result is a polynomial identity,
it applies to the skew adjacency matrix even when the
eliminated block is singular.

For distinct vertices $x,y$ in $W$, put
$r(x,y)=q(x,y)-q(a,x)-q(a,y)$. For three distinct vertices
$x,y,w$ of $W$, divide the identity by
$P_{\{a,x\}}P_{\{a,y\}}P_{\{a,w\}}$, which is nonzero.
The order of the left side is $r(x,y)$, the first two
terms have orders $r(x,w)$ and $r(w,y)$, and the third
has order at least $k-3t$ by nonnegativity of costs.
Taking orders gives
\[
          r(x,y)\ge \min\{r(x,w),r(w,y),k-3t\}.
\]
If $x,y$ are adjacent, adding an edge $xy$ to a minimum
matching on their complement gives $q(x,y)\ge k-t$.
Together with the hypotheses at $a$ this gives
$r(x,y)\ge k-3t$ on edges of $J[W]$, also when
$q(x,y)=+\infty$. Induction along a simple path in $J[W]$
propagates this inequality to every distinct pair.
Finally $q(x,y)\ge r(x,y)$ by nonnegativity.
\end{proof}

\section{Edge codes and localization in the matching dual}
\label{sec:localization}

The codes in this section depend only on the input section.
A laminar optimum dual for the global code is the starting point
for the localization of improving cycles. We first construct the
codes and then show how to shorten the dual tree and replace the
prices in its small branches.

\subsection{Edge codes from matching entropy}
\label{sec:codes}

At each vertex $v$, assign a binary word of length $w_e$ to
each incident edge $e$. The words for the two endpoints of an
edge may differ. The Kraft inequalities
$\sum_{e\ni v}2^{-w_e}\le1$ guarantee a prefix code at each
vertex. Sorting by length and assigning consecutive dyadic
intervals of lengths $2^{-w_e}$ constructs such a code. Each
interval starts at a multiple of its own length, since earlier
intervals have at least that length.

Let $\mathcal M(G)$ be the perfect matchings of $G$. For edge
marginals $x$ of a probability law on $\mathcal M(G)$, write
$F(x)=\sum_e x_e\log(1/x_e)$ and let $H(x)$ be the maximum
entropy of a law with those marginals. We use binary logarithms,
with the value zero for $0\log0$, and write $\mathrm e$ for the
base of the natural logarithm. The matching entropy theorem
\cite[Theorem 1.1]{entropy} gives
\begin{equation}\label{eq:entropy}
 F(x)-H(x)\le2\sum_e -(1-x_e)\log(1-x_e)
                 \le n\log\mathrm e.
\end{equation}
The theorem applies on the entire perfect matching polytope,
including its boundary. The second inequality uses
$-(1-t)\ln(1-t)\le t$ and $\sum_e x_e=n/2$.

Suppose $G$ is simple and admits a Pfaffian orientation.
Evaluate its oriented skew adjacency matrix $K$ at weights
$\sqrt{x_e}$. Each row has squared Euclidean norm
$\sum_{e\ni v}x_e=1$, by simplicity and the degree constraints.
Thus Hadamard's inequality and $\det K=(\Pf K)^2$ give
\[
   Z=\sum_{M\in\mathcal M(G)}\prod_{e\in M}\sqrt{x_e}
     =|\Pf K|\le1.
\]
Any law with marginals $x$ uses only matchings of positive
weight, so $Z>0$. The relative entropy of that law with
respect to the law proportional to $\prod_{e\in M}\sqrt{x_e}$
is nonnegative. Expanding it bounds the law's entropy by
$\log Z-\tfrac12\sum_e x_e\log x_e\le F(x)/2$.
Combining $H(x)\le F(x)/2$ with \eqref{eq:entropy} yields
the following bounds on a simple Pfaffian graph.
\begin{equation}\label{eq:pfentropy}
          F(x)\le2n\log\mathrm e,\qquad
          \log |\mathcal M(G)|\le n\log\mathrm e.
\end{equation}
For the second estimate use the marginals of the uniform law,
for which $H(x)=\log |\mathcal M(G)|$.

\begin{lemma}\label{lem:codebook}
On a matchable simple graph of order $n\ge2$, there is a
deterministic polynomial-bit-time procedure which either
certifies non-Pfaffianity or returns integer prefix-code lengths
satisfying
\[
           2\le w_e\le 3+\lceil\log(2n)\rceil,\qquad
           \max_{M\text{ perfect}}w(M)\le8n.
\]
\end{lemma}
\begin{proof}
Use the following construction with the family of all perfect
matchings and threshold $8n$. It also works for a family
specified by allowed cardinalities once an entropy bound on
its marginals is supplied. Start with counts $f_e=0$. At
stage $t=0,\ldots,n-1$ put
\[
                      w_e=2+\left\lceil
                             \log\frac{t+n}{f_e+1}
                            \right\rceil.
\]
After $t$ selections, each $f_e\le t$ and
$\sum_{e\ni v} f_e\le t$. The former inequality gives the
stated length range. The latter bounds the Kraft sum by
$(t+\deg(v))/(4(t+n))\le1$. Find a maximum-length matching
in the permitted family. Return the code if the length is
at most the threshold, or if the family is empty. Otherwise
increment the counts of its edges and continue.

For a fixed number $j$ of uncovered vertices, adjoin $j$
independent vertices adjacent to every old vertex by edges
of weight zero. The perfect matchings of this auxiliary
graph restrict to exactly the old matchings with $j$ uncovered
vertices. Their weights agree, since each new vertex must
match to a distinct old uncovered vertex. Maximizing over
permitted values of $j$ takes polynomially many weighted
matching calls. The ceilings can be evaluated by comparisons
with integer powers of two.

If all $n$ tests fail, let $x_e=f_e/n$ at the end. It is the
marginal of the uniform law on the recorded sequence, with
repetitions counted. The successive charges for any one
edge have denominators $1,\dots,f_e$ and numerators below
$2n$. Summing the charges, using $f!\ge(f/\mathrm e)^f$
and $\sum_e f_e\le n^2/2$, gives
\begin{equation}\label{eq:empirical}
 \sum_{t=0}^{n-1}w^{(t)}(M^{(t)})
    \le\sum_e\bigl((3+\log(2n))f_e-\log(f_e!)\bigr)
    \le nF(x)+\tfrac12(4+\log\mathrm e)n^2 .
\end{equation}
For perfect matchings of a simple Pfaffian graph, the right
side is less than $8n^2$ by \eqref{eq:pfentropy}. Yet a failed
stage records a length strictly above $8n$, so these stages
cannot all fail. To verify a failure certificate, check each
recorded matching and replay its charge and count update.
The inequalities use only the recorded sequence, so the
verifier needs no optimality checks.
\end{proof}

\begin{lemma}\label{th:snearcount}
In a matchable simple graph of even order $N$, the number
of matchings with at most $h$ holes is at most
$(h+1)^{N/2}|\mathcal M(G)|$ for even $h$.
\end{lemma}
\begin{proof}
For each such matching $M$, choose a perfect matching $P$
maximizing overlap with $M$. Their difference has no cycles,
since switching $P$ on a difference cycle improves overlap.
It consists of paths starting and ending with edges of $P$,
each accounting for two uncovered vertices of $M$, so there
are at most $h/2$ paths. Write $U$ for the union
of their vertices. Each $M$-edge on $U$ is absent from all
perfect matchings of $G[U]$. A perfect matching there using
such an edge would extend by $P$ on the complement, improving
overlap. Call these unusable edges dead in $G[U]$.

Describe $M$ by $P$ and, at every site of $P$, a symbol in
$\{0,\pm1,\ldots,\pm h/2\}$. Zero denotes an unchanged
site. Number the paths and choose a direction along each
one. The magnitude names the path, and the sign specifies
the direction through its matched edge relative to the
fixed vertex order.
For one path name, form a digraph on its sites with an arc
from one exit to another entry whenever the corresponding
edge is dead in $G[U]$. This digraph is acyclic because a
directed cycle would flip $P[U]$ to a perfect matching
using dead edges. A Hamilton path in a directed acyclic
graph fixes the full topological order, so the specified
path is unique. Simplicity fixes the connecting edges.
The described symbols thus recover $M$.
\end{proof}

\begin{lemma}\label{cor:sallholes}
Let $F$ be an odd set of $a$ vertices in a simple graph.
There is a deterministic polynomial-bit-time procedure
which either returns a prefix code on the induced graph
with lengths at most $3+\lceil\log(2a)\rceil$ and total
length at most $15a$ on all matchings with at most five
holes, or certifies that every matchable one-vertex
deletion of that graph is non-Pfaffian.
\end{lemma}
\begin{proof}
A singleton needs no codewords. Suppose a deletion $F-c$
gives a matchable Pfaffian graph of order $N=a-1\ge2$.
Consider a law on its matchings having at most six uncovered
vertices. Condition on exactly $j$ such vertices and let
$x^{(j)}$ be the conditional marginals. Use the same
augmentation by $j$ independent vertices as above,
completing the random matching by a uniformly chosen
bijection between the new vertices and its uncovered
vertices. For $j>0$, the edge probabilities at each new
vertex sum to one and are all at most $1/j$. Thus each
new vertex contributes at least $\log j$ to the marginal
entropy sum. If $y$ denotes the enlarged marginals,
$F(y)\ge F(x^{(j)})+j\log j$, also for $j=0$.

By Lemma~\ref{th:snearcount}, the enlarged graph has at
most $j!(j+1)^{N/2}|\mathcal M(F-c)|$ perfect matchings.
Bound $H(y)$ by the logarithm of this number and use
\eqref{eq:entropy} on the enlarged graph and
\eqref{eq:pfentropy} on $F-c$. Subtracting the entropy
of the added marginals and using $\log(j!)\le j\log j$ gives
\[
       F(x^{(j)})\le
       (2N+j)\log\mathrm e+\tfrac N2\log(j+1).
\]
Let $p_j$ be the probabilities of the hole counts and
$x_e=\sum_j p_jx_e^{(j)}$. Since $x_e\ge p_jx_e^{(j)}$,
expand each $x_e\log(1/x_e)$ over the values of $j$ and
bound its logarithm by $\log(1/(p_jx_e^{(j)}))$ on
positive summands. Using $\sum_e x_e^{(j)}\le N/2$ gives
$F(x)\le\sum_j p_j F(x^{(j)})+(N/2)\operatorname{Ent}(p)$,
where $\operatorname{Ent}(p)$ is the entropy of the hole count.
There are at most four possible even values of $j$. Using
$j\le N$ and $j\le6$, we get
$F(x)\le(3\log\mathrm e+\tfrac12\log7+1)N<7N$.

Now restrict any law on matchings on $F$ with at most five
holes to $F-c$. The result has at most six holes. The
original edge marginals at the star of $c$ add at most
$\log a$ to $F(x)$ because the incident edge choices and the
uncovered state there form a distribution on at most $a$
possibilities. Thus $F(x)<8a$ for this law. Run the empirical
procedure of Lemma~\ref{lem:codebook} on $F$ with these
allowed matching sizes, using a length threshold $15a$.
If all stages fail, the empirical marginals of the recorded
sequence satisfy this same estimate $F(x)<8a$ whenever a
matchable Pfaffian deletion exists. Then \eqref{eq:empirical}
bounds the total charge by less than $11a^2$, whereas the
failed stages contribute more than $15a^2$. The recorded
sequence is therefore a certificate excluding every such
deletion. If the tested family is empty, the initial code
suffices.
\end{proof}

Suppose a perfect matching of the full graph crosses $\delta(F)$
once, at a vertex $c\in F$. Its crossing edge and the edges
outside $F$ extend every perfect matching of $F-c$. For a
fixed full orientation this extension multiplies term signs
by one common factor, by the permutation argument of
Subsection~\ref{sec:sections}. Consequently a failure in
Lemma~\ref{cor:sallholes} proves that every orientation of
the full graph has both signs.

\subsection{Separating terminals with large signed prices}
\label{sec:gterminals}

Fix a perfect matching $P$ in a loopless labelled graph $H$.
Give each label $e=ij$ a length $w_e\ge0$, and take a
feasible tree dual with vertex prices $\lambda_i$ and tree-edge
lengths $z_F$, using the branch set $F$ to index an edge.
\[
 \lambda_i+\lambda_j\ge w_e+\operatorname{dist}(i,j),\qquad
 W=\sum_i\lambda_i-\sum_F z_F .
\]
Each positive tree edge separates odd sets. Place the
vertices at the leaves and choose an internal root, with
$d_i$ the depth of leaf $i$. Call a label \emph{root-crossing}
if the tree path between its endpoints passes through the
root. Assume that every matching earlier than $P$ has
opposite sign to $P$ and that every improving
$P$-alternating cycle uses a root-crossing label.

\begin{proposition}\label{prop:gterminals}
Split each root-crossing nonbase label $ij$ into a path
$i,s,t,j$, with $st$ in the enlarged base. Let $Y$ consist
of the new pairs and the endpoints of the root-crossing
edges of $P$. The remaining vertices $X$ are covered by
their base matching $M$. For every $L>0$, there is a
threshold $L<r<2L$ and a set of $O(1+W/L)$ pins on actual
edges of $P$ such that every surviving improvement meets
$Y$ only at terminals with $|q_y|<r$, where $q_y$ is the
terminal price defined below. Thus every base pair with a
terminal outside this price interval can be frozen.
\end{proposition}

\begin{proof}
\textit{Prices and the split graph.}
Write $k_F(P)=|P\cap\delta(F)|$. Allocate each positive
tree length with $k_F(P)=1$ to its unique crossing edge
of $P$. For $e=ij\in P$, let $a_e$ be its total allocation
and put $b_e=\lambda_i+\lambda_j-a_e$. The edge inequality
gives $b_e\ge0$. Summing the edge inequalities over $P$
and using $w_e\ge0$ gives the cut bound below. A positive cut
has odd crossing count, so any count greater than one is
at least three.
\[
 b_e\ge0,\qquad
 \sum_F z_F(k_F(P)-1)\le W,\qquad
 \sum_{e\in P} b_e = W+\sum_{F:k_F(P)>1} z_F \le 2W .
\]
For an actual root-crossing base pair $ij$ let $a_i,a_j$
be the amounts allocated on the respective arms to the root.
Set $q_i=\lambda_i-a_i$ and $q_j=\lambda_j-a_j$.
Thus $q_i+q_j=b_{ij}\ge0$.
If every positive cut is crossed once by $P$, each
positive length on these arms is allocated to $ij$.
In that case $a_i=d_i$ and $a_j=d_j$, so these terminal
prices equal the vertex prices minus their full depths.

Place each new terminal pair $s,t$ at the root with zero
pendant lengths, and use prices
\[
       q_s=\lambda_s=d_i-\lambda_i,\qquad
       q_t=\lambda_t=-q_s .
\]
Give $tj$ the old length $w_{ij}$ and the other two labels
length zero. The inequality on $is$ is an equality with
left side $d_i$, and that on $st$ has both sides zero.
The inequality on $tj$ follows from
$\lambda_i+\lambda_j\ge w_{ij}+d_i+d_j$.

Every enlarged perfect matching either uses $st$ or uses
both outer labels, so the split gives a bijection of perfect
matchings and lifts each alternating difference cycle.
Orient the split path consistently with the original label.
In the order along that directed path, write $u,s',t',v$
for its vertices. A matching using the original label
$u\to v$, together with the new pair $s'\to t'$ in the
fixed extension before splitting, replaces
$(u,v),(s',t')$ by $(u,s'),(t',v)$. The permutation of
these four entries is even. This gives a common sign
factor for all lifts, regardless of the endpoint order
used for the price formula. Give one outer label the
original priority coordinate and preferred value, and all
other new coordinates lower priority than every original
one. Thus comparisons are preserved. To implement a pin
on $st$, pin an edge of $P$ at one of the old endpoints of
$ij$. An original cycle avoiding this physical pin cannot
use $ij$, so its lift avoids the stipulated split-pair pin.

\textit{A weighted rank bound.}
Use a generic skew adjacency matrix $K$ of the enlarged graph,
with independent variables per label. The block $K[X,X]$
is invertible by $M$. Form the skew Schur complement
\[
 B=K[Y,Y]-K[Y,X]K[X,X]^{-1}K[X,Y].
\]
If $B[U,U]$ is nonsingular, the Schur determinant identity
makes $K[X\cup U,X\cup U]$ nonsingular. Its Pfaffian is
nonzero, so the graph on $X\cup U$ has a perfect matching.
This implies
\[
                   -\sum_{y\in U} q_y
                      \le \sum_{e\in M} b_e .                 \tag{*}
\]
Indeed a positive branch allocated to an edge of $M$
contains no terminals: a physical terminal in it would be
matched through the root and would give a second crossing,
and new terminals sit at the root. A branch allocated to
an actual terminal contains only that terminal. Thus every
branch allocated to $M$ or to a terminal of $U$ has its
whole odd side present in $X\cup U$. Summing the price
inequalities on the matching of $X\cup U$ pays for one
crossing per such branch. Subtract these allocations from
the vertex prices to obtain $(*)$, using $b_e$ on $M$
and $q_y$ on $U$. Allocations are disjoint as sets of
positive tree edges.

For real $r$ put $N_r=\{y:q_y<-r\}$ and
$T_r=\{y:q_y<r\}$. Then
\[
       \int_{-\infty}^{\infty}
           \operatorname{rank} B[N_r,T_r] \;dr
                        \le 2\sum_{e\in M} b_e .                \tag{**}
\]
To see this, order the terminals by nondecreasing $q$. By
lower triangular congruence reduce $B$ to a skew matrix
with at most one nonzero in any row or column. More explicitly
take the first nonzero row and its first nonzero column,
say $i<j$. Clear the rest of row $i$ by adding column $j$
to later columns with suitable coefficients and performing
the corresponding row operations. Similarly clear column
$j$ elsewhere using row $i$ on rows later than $i$.
Remove this pivot pair and repeat in the inherited order.
The accumulated matrix has the form $A B A^{\mathsf T}$
for invertible lower triangular $A$. Every leading rectangular
rank is unchanged, since both restricted triangular factors
are invertible.

A nonzero entry at $(i,j)$ of the reduced matrix contributes
one to the integrand exactly for $q_j<r<-q_i$. Since the
nonzero entries occupy distinct rows and columns, the rank
counts these entries. Every pair contributes
$2\max(0,-q_i-q_j)$ to the integral. Keep the pairs with
positive contribution, and let $I$ be their endpoints.
The reduced principal matrix on $I$ is nonsingular. Expanding
its Pfaffian under the congruence gives some set $U$ of
$|I|$ distinct indices for which both $\det A[I,U]$ and
$\operatorname{Pf} B[U,U]$ are nonzero. This expansion is
the usual exterior-power expansion, or follows by
multilinearity and alternation. In increasing orders, each
index of $U$ is at most the corresponding index of $I$ by
triangularity. Hence the integral is
$-2\sum_{i\in I}q_i\le -2\sum_{y\in U}q_y$, proving $(**)$.

For $r>0$ off the price breakpoints, score a terminal $-1$
if in $N_r$, $+1$ if outside $T_r$, and zero otherwise.
The sum of the two prices of each base pair is nonnegative.
If one terminal has price below $-r$, its mate has price
above $r$, so each pair has nonnegative score sum. The
integral of a terminal's score over $r>0$ is its price.
For a new pair the score sum is identically zero.
The integral of the rank is at most $2\sum_{e\in M}b_e$
and the integral of the scores is at most $\sum_{e\in P\setminus M}b_e$.
Since $\sum_{e\in P} b_e\le2W$, some
$L<r<2L$ has
\[
    \operatorname{rank} B[N_r,T_r]
     +\sum_{y\in Y}\operatorname{score}(y)\le 4W/L.
\]
Pin all terminal pairs with positive score sum, at cost no
greater than the sum of the scores. Every remaining pair
has two neutral terminals or two terminals of opposite score.

\textit{From rectangular rank to a transversal.}

Write $N=N_r$, $T=T_r$ and $k=\operatorname{rank}B[N,T]$.
There are at most $6k$ additional base pins meeting all
alternating paths with distinct ends in $T$, one end in $N$,
and interior in $X$. Here the end edges are nonmatching.
Delete the terminal pairs with positive score before applying
the separation argument. The restricted boundary rectangle has rank
at most $k$. We relabel the surviving terminal sets as $N,T$.
For this assertion only, discard the terminals outside $T$.
For each $y\in N$ retain $y$ as an interior vertex, pair it
to a new vertex $y'$ and put a new terminal $y''$ adjacent
only to $y'$. Treat $yy'$ as a marked interior site. The
unmarked terminals are $T\setminus N$. For the original
labels one may keep the base terminal edges as ordinary
edges of the auxiliary skew graph. No negative terminal
has a base mate in $T$, and a base edge between two unmarked
terminals cannot occur on one of the required paths.

The Schur complement on the new terminal set is
$D_0 B[T,T]D_0$ after identifying $y''$ with $y$. Here
$D_0$ is diagonal, with entries $1$ on $T\setminus N$
and, up to sign, the ratio of the pendant label variable
to the new matched-edge variable on $N$. To see this,
eliminate $X$ first. In the order $N,\{y':y\in N\}$ the
remaining interior block is
$\bigl(\begin{smallmatrix}B[N,N]&R\\-R&0\end{smallmatrix}\bigr)$,
where $R$ is diagonal with entries the signed matched-edge
variables. Its inverse has diagonal blocks $0$ and
$R^{-1}B[N,N]R^{-1}$ and off-diagonal blocks $-R^{-1}$ and
$R^{-1}$. Substitution into the Schur formula gives the
diagonal congruence. Any direct labels within the new
terminals may be kept for this computation, since they
affect neither the transfer columns nor their derivative.

Varying the new matched-edge variables differentiates the
two diagonal factors separately. The derivative of $D_0$
is supported on $N$, so each term has rank at most $k$
by the bound on the rank of $B[N,T]$.
For any subset of marked pairs the same bound holds when
only those variables are varied. If their paired transfer
columns are independent, this derivative has rank twice
their number by the inverse differentiation identity used in
Lemma~\ref{lem:varshift}. Thus the largest
independent paired family of marked sites has size at most
$k$. Apply the alternating path transversal of
Theorem~\ref{th:algwideschur} to these marked sites.
Every required original path extends to one through a marked
site by adding its pendant length-two tail at each negative
end. The obtained pins transfer directly to base sites of
$X$ or to the base pair of the corresponding old terminal.
The argument also treats paths consisting of a single
original edge. Together with the score pins, the number
of pins up to this point is at most $24W/L$.

\textit{The high terminals form an odd-group projection.}

Remove all pinned base pairs. Restrict $X,M$ and the terminal
classes accordingly. Write $O$ for the remaining neutral
terminals, $N$ for the negative ones and $P_+$ for the positive
ones. The last two sets have equal order and are paired
bijectively by the base. No alternating path with distinct
ends in $N$ and interior in $X$ remains, nor one from $N$ to
$O$ with interior in $X$.

In the graph on $X\cup N$, the matching $M$ is maximum
by the absence of the first kind of path. Take its
Gallai--Edmonds decomposition $D,A,C$. Thus $D$ consists
of the vertices exposable by a maximum matching. Its
components are odd factor-critical groups. The vertices of
$A$ are matched into distinct groups, $C$ is matched
internally, and each remaining group contains one hole of
$M$. In particular the number of groups is $|A|+|N|$ and
$N\subseteq D$. There is no edge from $D$ to $O$. Indeed
each member of $D$ either is a hole in $N$ or lies at the
end of an even alternating path from one. For a covered
vertex of $D$, take the path component of the symmetric
difference with a maximum matching exposing that vertex.
The path is even, since neither maximum matching has an
augmentation. Its vertices after the first lie in $X$
because the holes of $M$ are in $N$. Appending an edge
to $O$ contradicts the second path exclusion.

All group contacts therefore lead to $A\cup P_+$. In
every remaining perfect matching each group needs an odd
positive number of contacts, and these single vertices
are exactly as numerous as the groups. Thus there is just
one contact per group, with no other use of the single
vertices. The base has this form. Every improving cycle
visiting a high terminal lies wholly in the union of the
groups and $A\cup P_+$.

There is no improving cycle internal to any one group.
It could use no actual root-crossing base edge, since no
complete such pair lies in $X\cup N$. It could use no
split root-crossing wire, since this would require both of
its new base terminals and no such pair lies in $X\cup N$.
This contradicts the root condition for any internal
improvement. Apply the unrestricted-size case of
Lemma~\ref{lem:oddpriority}, freezing the exterior
and keeping the preceding pins. A constant number of
further pins excludes every improvement in this region.
All auxiliary pins can be implemented by physical pins as
described above, with at most one physical pin per
auxiliary pin. Hence at most $24W/L$ plus the constant
of Lemma~\ref{lem:oddpriority} pins suffice.
\end{proof}

In the original graph, freeze each root-crossing base edge
with a terminal of absolute price at least $r$, and forbid
each root-crossing nonbase label whose split pair has such
a terminal. Every original improvement avoiding the
recorded pins remains in this restriction with its original
comparison and sign. The decoder later needs only the
recorded physical pins.

\subsection{Excluding visits deep in large branches}
\label{sec:trunk}

Keep the setting of Subsection~\ref{sec:gterminals}, with $n$
physical vertices and $L\ge1$. Assume each positive length is
on a cut crossed exactly once by $P$. This can be arranged
by setting to zero the lengths of cuts with at least three
crossings. Their total length is at most $W/2$, since each
such cut contributes at least $2z_F$ to
$\sum_F z_F(k_F(P)-1)\le W$. The objective increases by the
total length removed. The underlying tree, its root and its
branch sizes are fixed for this operation. Below, $W$ is the
objective after this adjustment.

Call a tree edge \emph{large} if its descendant branch
contains more than $L$ physical vertices before any
deletions. Large edges precede all small edges on a root
path. The \emph{large depth} of a leaf is the sum of the
large lengths on its root path. Call a leaf \emph{deep}
if this depth is at least $8L$.

At a given depth, the positive large edges passing through
that depth have disjoint descendant branches and there
are at most $n/L$ of them. Integrating over depths in
$[0,h]$ bounds the total large-edge length in that range
by $hn/L$. In particular the length is at most $n$ for
$h=L$ and at most $8n$ for $h=8L$.

\begin{proposition}\label{prop:trunk}
At most $O(1+(W+n)/L)$ pins of $P$ suffice to exclude every
improving cycle meeting any deep vertex.
\end{proposition}
\begin{proof}
Use the split graph and sets $X,Y$ of
Proposition~\ref{prop:gterminals}. That proposition gives
pins ensuring every surviving improvement uses only neutral
terminals, of $|q_y|<2L$. Pin also each actual terminal pair
with at least one arm of large depth at least $L$. This costs
at most $n/L$ pins, since the initial portions through
depth $L$ of such arms use disjoint positive lengths, totaling
at most $n$. Their disjointness follows from uniqueness
of the crossing on every positive edge.
Let $Y_0$ be the neutral terminals outside these
additionally pinned pairs. Every terminal in $Y_0$ has
large depth less than $L$, including the auxiliary
terminals at the root.

Keep the entire original $X$, including any previously pinned
sites in it. In
\[
                     V=K[Y_0,X]K[X,X]^{-1}
\]
mark each site of $M=P[X]$ with a deep endpoint. Suppose
$k$ marked sites have jointly independent columns, let $U$
be their $2k$ vertices, and choose $2k$ rows $Y'$ giving
a nonsingular minor on these columns. Replacing rows of
$K[X,X]$ by those selected terminal rows and multiplying
by $K[X,X]^{-1}$ shows
\[
               \det K[(X\setminus U)\cup Y', X]\ne0 .
\]
Expand this determinant over permutations and edge labels.
A selected entry gives an arc from its row vertex to its
column vertex. The vertices in $Y'$ have only outgoing
arcs, the vertices in $U$ have only incoming arcs, and
each other vertex of $X$ has one of each. Thus a term
consists of $2k$ vertex-disjoint paths from $Y'$ to $U$
and disjoint cycles on the other vertices, allowing a
doubled edge as a cycle of length two. Terms containing
an odd cycle cancel in pairs by reversing the cycle
whose least vertex is first in the fixed order. The row
permutation sign stays the same, and reversing an odd
number of skew entries negates their product. Nonvanishing
therefore gives a term with all cycles even.

Adjoin the $k$ base edges on $U$. The resulting multigraph
has degree two throughout $X$ and degree one on $Y'$. Its
components are even cycles or paths between terminals.
The added edges join the paths in pairs at their ends in
$U$. An odd branch with length allocated to $M$ contains
no terminal. Its crossing count is even by the degree
sum there. If the count were zero the branch would consist
of even cycles, contradicting its odd cardinality. Thus
it has at least two crossings. A positive branch on the
arm of an actual selected terminal contains exactly one
terminal of the multigraph, of degree one. Its crossing
count is odd by the same degree sum, so it has at least
one crossing.
Since every positive length was uniquely allocated, these
obligations have total weighted value
\[
                  A=2\sum_{e\in M}a_e+
                     \sum_{y\in Y'}a_y ,
\]
where $a_y=0$ at a stub. The total tree distance of the
multigraph edges is at most
\[
      2\sum_{i\in X}\lambda_i+\sum_{y\in Y'}\lambda_y
       = A+2\sum_{e\in M} b_e +\sum_{y\in Y'}q_y
       \le A+2W+4kL .
\]
Here the clean-cut assumption gives $\sum_{e\in P}b_e=W$.

On large lengths between depths $L$ and $8L$, the
contribution to $A$ is at most $16n$, since the total
length in this range is at most $8n$ and each obligation
has multiplicity at most two. At least $k$ of the original
$2k$ paths end at deep vertices, since each selected site
has a deep endpoint. Concatenating the tree paths of the
edges of such a path gives a walk from a terminal of large
depth less than $L$ to a deep leaf. This walk traverses
the large edges on the deep leaf's root path between
depths $L$ and $8L$ and pays at least $7L$ in that range.
The obligations counted by $A$ still hold outside the
range, giving
\[
                     7kL-16n\le 2W+4kL .
\]
By the paired-column transversal of Theorem~\ref{th:algwideschur},
at most $6k$ further sites or terminals suffice, using the
maximum possible $k$. Pins on auxiliary pairs transfer as in
Subsection~\ref{sec:gterminals}. Any remaining improvement
meets $Y$ by the root hypothesis. A deep visited vertex
would be in $X$ and would lie on a segment between successive
distinct terminals in $Y_0$ through a marked matched site.
The segment starts and ends off the base, contradicting this
transversal. This proves the proposition.
\end{proof}

\paragraph{Deleting sites and shortening the tree.}
Freeze the recorded pins and delete all sites having a deep
endpoint. Every improving cycle avoiding the pins survives
these deletions. For any deletion of whole base sites, an
old positive branch has even residual size exactly when
its unique base crossing was deleted. The other deleted
vertices in the branch come in whole pairs. Set the length
of each such even cut to zero. The remaining vertex prices
are still feasible because distances only decrease.
The sum of the deleted vertex prices pays for all the
lengths set to zero, by summing the old inequalities on
the deleted base edges and using $w_e\ge0$. The objective
therefore does not increase. Each remaining positive
branch has odd order and retains its unique crossing.
Keep the original tree-edge indices through this step,
so separate lengths are still counted separately if their
surviving branch sets coincide.

Set all remaining large lengths to zero. The increase in
objective is at most $8n$. Indeed any large edge reaching
depth at least $8L$ has only deep descendants and its
length has already been set to zero. Every retained large
length was therefore within the range counted above.
For each surviving leaf, use the first positive tree edge
on its root path to define its patch, or use the leaf as a
singleton if there is no such edge. The resulting patches
are disjoint, odd, and of size at most $L$. Each has one
base edge leaving it, including singleton patches since
$P$ covers the surviving vertices. Each patch lies wholly
in one of the original branches below the root. Thus an
improvement still uses an edge between patches, by the
root hypothesis. Previously pinned sites can be fixed by
forbidding competing labels.

\subsection{Replacing the internal prices of a small branch}
\label{sec:sreset}

Let $F$ be the vertex set of a patch, meaning a branch to
be replaced in the price tree. A matching on the patch
uses only edges with both endpoints in $F$, and $U(M)$
denotes the vertices it leaves uncovered. The demand
$q_i$ is a lower bound on the residual price at $i$ after
subtracting depth from the point of attachment. A demand
can be negative.

\begin{samepage}
\begin{lemma}\label{lem:sreset}
Let $F$ be an odd vertex set with no connectivity assumption.
Give its internal edges nonnegative lengths $w_e$. Take
$L>0$, $K,A\ge1$, a real budget $p$, and real demands
$q_i\le K L$ satisfying
\[
       w(M)+\sum_{i\in U(M)}q_i\le p
             \qquad\text{for every matching }M\text{ in }F.
                                      \tag{4.1}\label{eq:patch-budget}
\]
Suppose a matching $M_c$ leaves just $c$ uncovered, with
$q_c\ge -K L$. Let $0\le v_e\le w_e$ be replacement lengths
with $v_e\le A L$ and
\[
             v(M)\le A L
         \quad\text{whenever } |U(M)|\le 3 .
                                        \tag{4.2}\label{eq:patch-cost}
\]
Put $D=2A+3K$. There is a laminar family of positive lengths
$z_G$ on odd sets $G\subseteq F$, possibly including $F$,
and there are vertex prices $\lambda_i$ such that, writing
$d_i=\sum_{G\ni i}z_G$ for depth from the point of attachment,
\[
\begin{gathered}
 \lambda_i-d_i\ge q_i,\qquad
 \lambda_i+\lambda_j\ge v_{ij}+
             \sum_{G:\,|G\cap\{i,j\}|=1}z_G,\\
 \sum_{i\in F}\lambda_i-\sum_G z_G\le p,\qquad
 0\le d_i\le (D+A/2)L,\qquad
 |\lambda_i|\le (2D+2A)L .
\end{gathered}
\]
In particular the bounds on depth and price do not depend
on $p$. For rational data the replacement can be made in
polynomial bit time.
\end{lemma}
\end{samepage}

\begin{proof}
First raise the low demands to $\widehat q_i=\max(q_i,-D L)$.
We prove \eqref{eq:patch-budget} with $v,\widehat q$ in
place of $w,q$.
Given $M$, let $S=\{i\in U(M):q_i<-D L\}$ and $k=|S|$.
The case $k=0$ follows at once. For $k\ge1$, superpose
$M$ and $M_c$, keeping their common edges as doubled
components and retaining isolated vertices. Mark all
components containing $c$ or a member of $S$. There are
at most $k+1$ such components.

Use $M$ off the marked components and $M_c$ on them.
This leaves $c$ and the unmarked holes of $M$ uncovered.
Apply \eqref{eq:patch-budget} to this matching. By
$v\le w$ and nonnegativity of the lengths on the marked
components, the unmarked contribution is at most
$p-q_c\le p+K L$. The demands at the unmarked holes agree
with their raised values.

Each marked component away from $c$ is an alternating path
with two holes of $M$, at least one in $S$. The component
containing $c$ has one hole of $M$, including when $c$ is
isolated. Using the part of $M$ on any one marked component
and $M_c$ elsewhere therefore gives at most three holes.
By \eqref{eq:patch-cost} and nonnegativity, the length of
the part of $M$ on that component is at most $A L$.
At most $k+1$ marked holes lie outside $S$. The raised
score of $M$ is thus at most
\[
        p+K L+(k+1)(A+K)L-kD L
        =p+(1-k)(A+2K)L\le p .
\]

Now maximize the unrestricted matching weight in $F$ with
edge weights $a_{ij}=v_{ij}-\widehat q_i-\widehat q_j$.
Adding $\sum_i\widehat q_i$ to the maximum gives the
largest raised score, which is at most $p$. The matching
polytope has degree upper bounds of one and odd-set
upper bounds of $(|G|-1)/2$ on the number of internal
edges. Use an optimal laminar dual in the form of the
Cunningham--Marsh formula \cite[Theorem 25.2]{schrijver},
scaling rational weights to integers if necessary. Negative
weights may be omitted because their edges cannot improve
a matching and nonnegative dual variables already pay
their inequalities. The
nonnegative degree variables are $y_i$, and write its
nonnegative odd-set variables as $2z_G$ for odd sets
of size at least three. Thus
\[
  y_i+y_j+2\sum_{G\supseteq\{i,j\}}z_G\ge a_{ij},\qquad
  \sum_i(\widehat q_i+y_i)+\sum_G(|G|-1)z_G\le p.
\]
Set $\lambda_i=\widehat q_i+y_i+d_i$. The residual price
is $\widehat q_i+y_i\ge q_i$. In the edge inequality,
$d_i+d_j$ counts an odd set containing both ends twice
and an odd set separating them once, giving the stated
metric form. Since $\sum_i d_i=\sum_G |G|z_G$, the
dual objective is at most $p$.

To bound $d_i>0$, take the smallest positive set containing
$i$. Complementary slackness gives a tight internal edge,
since an optimum matching uses $(|G|-1)/2\ge1$ edges
inside this set. Every positive set containing $i$ contains
both ends of this edge by laminarity. Its equality gives
$2d_i\le(A+2D)L$. If $y_i>0$, a tight incident edge gives
$\widehat q_i+y_i\le (A+D)L$ by nonnegativity of the other
dual variables and $\widehat q_j\ge-DL$. The same upper
bound holds when $y_i=0$. The lower bound
$\widehat q_i+y_i\ge-DL$ finishes the price estimate.
For the algorithmic claim, keep the vertex and blossom
variables of the primal--dual weighted matching algorithm
\cite[Section 2 and Appendix A]{gabowdual}. In the
unrestricted version, initialize the vertex variables to
a common nonnegative value covering every edge, then
stop if all vertices are matched or if the common price
of exposed vertices reaches zero. For the latter event,
truncate the last dual adjustment if needed. Exposed
vertices are outer throughout each adjustment and their
prices decrease by the full step, so their common price
is always a global minimum. The truncation keeps every
degree variable nonnegative and gives zero price at each
exposed vertex. Together with the usual matched-edge and
blossom tightness conditions, this is complementary
slackness for unrestricted matching. The retained positive
blossoms are laminar. The truncation adds only a stopping
test to the searches. The algorithm uses polynomially
many operations, and clearing denominators and using
the exact dual adjustments gives polynomial bit complexity.
One may keep only a maximum-weight label in each parallel
class for this computation. Its inequality implies those
of the other labels with the same ends.
\end{proof}

\begin{corollary}\label{cor:sreseteven}
The same conclusion holds for an even patch with a perfect
base matching. In this case there is no condition involving
$c$, and \eqref{eq:patch-cost} is required only for matchings
with at most two holes.
\end{corollary}
\begin{proof}
For any matching $M$, put $S=\{i\in U(M):q_i<-DL\}$ and
$k=|S|$ as in the odd case. Superpose $M$ with the perfect
base, marking only the components meeting $S$. There are at most $k$ such
components, all paths with two $M$-holes. The unmarked
contribution is at most $p$ by filling the marked
components with the base. A single marked path extends
by the base to a matching with two holes, so the total
of marked lengths is at most $kA L$, and at most $k$
marked holes lie outside $S$. Thus the clipped score is
at most $p+k(A+K-D)L\le p$. The unrestricted matching
dual argument applies verbatim.

In particular if $F$ is odd with \eqref{eq:patch-budget}
and $c$ is deleted, the remaining patch satisfies
\eqref{eq:patch-budget} with budget $p-q_c$,
because every matching on $F-c$ leaves $c$ as an extra
hole on $F$. This deduction uses the original value of
$q_c$, without a cap or a lower bound. A base crossing
$F$ only at $c$ induces the required perfect base on
$F-c$. The new price tree uses only odd subsets of
$F-c$, so no old entering edge of the even patch is needed.
\end{proof}

\paragraph{Obtaining the hypotheses.}
For a patch represented by a branch of an old price tree,
include in the patch all edges below its point of attachment,
including its entering edge or the retained part of that
edge. Use old internal depths $d_i^0$ from this point,
prices $\lambda_i^0$, and budget
$p=\sum_{i\in F}\lambda_i^0-\sum_{G\subseteq F} z_G^0$
over these tree edges. Any demands
$q_i\le \lambda_i^0-d_i^0$ give \eqref{eq:patch-budget}.
To see this, sum the old edge inequalities on $M$ and
the residual-price inequalities at the holes. Each
internal tree edge with odd side $G$ then has its length
subtracted once per crossing of $M$ and once per hole in
$G$. This combined count is odd, by counting the vertices
of $G$, and hence is at least one.
Demands may be reduced to $K L$ before applying the lemma
as long as the resulting allowances suffice on retained
external labels. One contact of the specified base must
still have demand at least $-K L$. Any external label
whose two demands cover its length and the distance
between the two attachment points remains feasible after
replacement. Thus disjoint patches can be treated at once.

For \eqref{eq:patch-cost}, take a containing odd patch $F_0$
of size $m\le L$
on which the code of Lemma~\ref{cor:sallholes} succeeds.
Allow $F$ to be obtained from an original branch
$F^*\subseteq F_0$ by deleting whole internal base pairs.
Suppose one perfect matching crosses both $F^*$ and $F_0$
once. Its restriction to $F_0\setminus F^*$ leaves at most
two holes, because every edge leaving this difference
crosses at least one of those two boundaries. Restore the
deleted base pairs on $F^*\setminus F$. Thus each matching
on $F$ with at most three holes extends to one on $F_0$
with at most five holes. The local code gives
length at most $15m$ on it. This argument needs no
agreement between the specified base contact and the
matching witnessing the two boundary counts.
For the even version on $F-c$, two holes there give at
most three on $F$ after counting $c$, so the same local
code bound applies.

For each eligible internal label, choose the shorter of
the old and local codes, breaking ties in favor of the old
code. Elsewhere use the old code. Prepend one bit specifying
the chosen codebook to every word. Within either choice,
the retained words are a subset of a prefix code, and the
two choices start with different bits. For price replacement
use the chosen lengths before this bit. They satisfy
\eqref{eq:patch-cost} with $A=15$ by the extensions just
described, and each internal length is at most $15L$ by
the local single-edge bound. Increase each vertex price by
$1/2$ after replacement to pay for the extra bit on every
label. This adds half the number of remaining vertices to
the objective. The decoder identifies the local code from
the maximal containing patch $F_0$ of the current vertex.

\section{Construction of the witness list}
\label{sec:construction}

We first bound the code cost of an entire alternating segment in
a graph with bounded dual depth and prices. We then combine this
bound with the localization of Section~\ref{sec:localization} to
give the section procedure required by Lemma~\ref{lem:sections}.

\subsection{Encoding alternating segments}
\label{sec:flatwalk}

Consider a labelled graph $H$ on at most $n$ vertices, with
a perfect matching, integer edge code lengths $w_e\ge1$,
and an upper dual as in Subsection~\ref{sec:gterminals}.
For each label $e=ij$ assume $\lambda_i+\lambda_j\ge
w_e+\operatorname{dist}(i,j)$. Let the depth of the rooted
tree be at most $2L$, the prices satisfy $|\lambda_i|\le40L$,
and the dual objective $W=\sum_i\lambda_i-\sum_F z_F$ be at
most $B$, where $L\ge\lceil\log(2n)\rceil$ is an integer.
In particular, $w_e\le80L$ for every label. The following
estimate charges an alternating segment to the sites it
visits, so the segment can later be encoded even when the
decoder does not have the base matching.

\begin{lemma}\label{lem:flatwalk}
For any matching $M$ with at most $h$ uncovered vertices, there
are integer weights $b_e$ on its sites with
\[
    w_e\le b_e\le81L,\qquad \sum_{e\in M} b_e\le 2B+84hL+n.
\]
For every simple $M$-alternating path $A$,
\[
              \sum_{e\in A\setminus M}w_e
                  \le \sum_{e\in A\cap M} b_e+84L.
\]
\end{lemma}
\begin{proof}
Write $a_F=|M\cap\delta(F)|$ and let $Q$ be the vertices
uncovered by $M$. Allocate each positive length with
$a_F=1$ to the unique edge of $M$ crossing that cut. Let
$\alpha_e$ be the total allocation to $e=uv$ and set
$b_e=\lceil\lambda_u+\lambda_v-\alpha_e\rceil$.
The allocation is at most $\operatorname{dist}(u,v)$, so
the edge inequality gives $b_e\ge w_e$. The price bound
gives the upper bound on $b_e$.

If $a_F=0$ for a positive cut, its odd branch contains an
uncovered vertex. Its tree edge therefore lies on a root
path from $Q$, which gives $\sum_{F:a_F=0}z_F\le2hL$.
Summing the edge inequalities over $M$ and using
$w(M)\ge0$ gives
\[
 \sum_{F:a_F\ge2}(a_F-1)z_F
 \le W-\sum_{v\in Q}\lambda_v+\sum_{F:a_F=0}z_F
 \le B+42hL .
\]
Before rounding, the sum of the site weights is
$W-\sum_{v\in Q}\lambda_v+\sum_{F:a_F\ne1}z_F$.
The missed lengths contribute at most $2hL$, the multiply
crossed lengths at most $B+42hL$, and the uncovered
vertex prices at most $40hL$. Rounding adds at most $n$.

On $A$, the difference between the price sums on edges
outside and inside $M$ has contributions only at the two
ends, since internal vertex prices cancel. This difference
is at most $80L$. For a length allocated to a matched
edge of $A$, either a nonmatching edge of $A$ also crosses
the cut and pays this length via its tree distance, or the
cut has exactly one crossing on $A$. Cuts in the latter
case separate the ends of $A$, and their lengths sum to
at most the distance between those ends, which is at most
$4L$. Thus the nonmatching tree distances pay for all but
at most $4L$ of the allocations on $A\cap M$. Combining
this with the endpoint price bound proves the path estimate.
\end{proof}

\begin{proposition}\label{prop:flatwalk}
In the setting above, fix a perfect matching $P$, a priority
order and an orientation. Suppose every perfect matching earlier
than $P$ has sign opposite to $P$. There are pins making $P$ the
first perfect extension that can be described by
$O(1+(B+n)/L)$ individual labels and $O(1+(B+n)/L)$ walks.
For a walk, pin the edges at one specified parity of step indices.
The walks have total edge code length $O(L)$.
\end{proposition}
\begin{proof}
\textit{A Pfaffian cofactor.}
If there is no improving cycle, use the empty description.
Otherwise take the first edge $e$ that is the earliest
introduced edge of some improving cycle, in the induced order
of Subsection~\ref{sec:signpriority}. Delete all nonbase edges
preceding $e$ in this induced order. No improving cycle uses
any deleted edge, since its earliest introduced edge would
then precede $e$. Every perfect matching containing $e$ in
this restriction is earlier than $P$, since $e$ is its
earliest introduced edge and has improving status. Form $J$
by deleting the endpoints of $e$. The cycle witnessing $e$
shows that $J$ has a perfect matching. All its perfect
matchings lift by adjoining $e$, and the lift multiplies the
term signs by a common factor. Thus the inherited orientation
of $J$ is Pfaffian.

Pin the edges of $P$ at the endpoints of $e$. If $e$ is parallel
to an edge of $P$, the restriction of $P$ to $J$ is perfect and
the Pfaffian orientation of $J$ rules out any surviving improving
cycle. Otherwise denote the restriction of $P$ to $J$ by $M_0$.
It has exactly two uncovered vertices. All improving cycles
avoiding the pins are in $J$ and use only sites of $M_0$.

\textit{Two searches.}
Give each vertex $v$ the surcharge $f(v)=w_e$ if it is an
endpoint of $e\in M_0$, and $f(v)=0$ if it is uncovered by
$M_0$. Then $\sum_v f(v)=2w(M_0)\le2w(P)\le2B$ by dual
feasibility. For any current matching $M$ of $J$ exposing two
vertices, apply Lemma~\ref{lem:flatwalk} on $H$, where it has
at most four uncovered vertices, including the deleted
endpoints of $e$. Give each $M$-site $uv$ the search weight
$b^M_{uv}=b_{uv}+f(u)+f(v)$. For either search these weights
satisfy
\[
 b^M_{uv}\le241L,\qquad
 U_M:=\sum_{uv\in M} b^M_{uv}\le4B+336L+n .
\]
Use the integer scale $S=512L$ in Lemma~\ref{lem:choice}.
Every comparison made for the cycle family changes only
sites common to $P$ and the current $M$. Freezing the other
sites gives the sign hypothesis of Lemma~\ref{lem:geominside}
by lifting each change to $P$ on the original graph.

Run the first search with $M_0$ from one of its two holes,
and denote the other hole by $a$. If the search pins meet
the family, use just those pins in addition to the initial
pins. Otherwise the search gives an avoided set $Z_1$, a set
$D_1\subseteq Z_1$, and an augmentation or a connected
subgraph $W_1$. In the augmentation case retain that path
and omit the second search. In the subgraph case, take a
vertex $v\in W_1$ and flip its even witness. This gives a
matching $M_1$ of $J$ with holes $a,v$.

In the subgraph case, record the suffix of the first
witness from Lemma~\ref{lem:choice}, with the parity of
its $M_0$-edges.
A changed site of $M_0$ with an endpoint outside $Z_1$
has an endpoint outside $D_1$, so its matched edge occurs
in the suffix and is pinned. Every other changed site is
contained in $Z_1$, which the remaining cycles avoid.
Thus each remaining cycle is supported on common sites
of $M_0$ and $M_1$. The suffix has site weight at most $7S$,
so its total code length is at most $14S+84L$ by
Lemma~\ref{lem:flatwalk}, counting both parities.

If the recorded pins meet the family, stop. If the first
search gave $W_1$ and cycles still survive, run the second
search from $a$ with $M_1$. If its pins meet the family,
keep them and the previously recorded pins. Otherwise the
second search gives $Z_2$, $D_2\subseteq Z_2$, and an
augmentation or a connected subgraph $W_2$. When both
subgraphs occur, any surviving cycle lies in both. Choose
a vertex $u$ on such a cycle. Then $u\ne v$, since $v$ is
uncovered by $M_1$ and the cycles use only its sites.
For an omitted search use $Z_i=D_i=\varnothing$.

\textit{One cost function for both searches.}
Let $Z=Z_1\cup Z_2$ and $D=D_1\cup D_2$. Assign cost zero to
every edge of $M_0$ and every edge with both ends in $D$.
Give every other label $g=xy$ cost
\[
                   c(g)=w_g+f(x)+f(y).
\]
For any search witness or augmentation under consideration,
the edges it adds to the current matching are the
nonmatching edges of the path. Those of positive cost have
an endpoint outside $D$, hence outside the corresponding
$D_i$, so they lie in the suffix guaranteed by
Lemma~\ref{lem:choice}. On a simple alternating suffix,
these nonmatching edges use each vertex at most once.
The $f$-charges at vertices covered by matched edges of the
suffix are paid by their site surcharges, and any other
$f$-charges are at the two ends, totaling at most $160L$.
Lemma~\ref{lem:flatwalk} pays the code lengths with the
$b$ part of the site weights and an additive $84L$. Thus
the increase in cost from a flip is at most
\[
                 t:=7S+244L ,
\]
which also bounds each individual edge cost.

In particular, $M_1$ has cost at most $t$ when it is used,
because $M_0$ has cost zero. If either search augments, its
output gives a perfect matching of cost at most $2t$.
Otherwise write $k$ for the minimum perfect matching cost
in $J$ and use the notation $q(x,y)$ of Lemma~\ref{lem:pivot}.
For every $w\in W_1$, flipping its first-search witness from
$M_0$ gives $q(a,w)\le t$. The second-search witness to
$u\in W_1\cap W_2$ gives $q(v,u)\le2t$, since its starting
matching is $M_1$. The first search leaves $a$ outside
$W_1$, and $v,u$ are distinct vertices of the connected
subgraph $W_1$. Lemma~\ref{lem:pivot} therefore gives
$k-3t\le q(v,u)\le2t$. In every case the minimum perfect
matching cost is at most $5t$.

\textit{Encoding the final augmentation.}
Let $Y$ be a minimum-cost perfect matching of $J$ that
maximizes overlap with $M_0$ among the minima. Every
alternating cycle in $Y\triangle M_0$ could be flipped in
$Y$ to restore its zero-cost $M_0$-edges. This would lower
the cost or leave the cost unchanged and increase overlap.
Thus $Y\triangle M_0$ is a single augmenting path, since
its only degree-one vertices are the two holes of $M_0$.

In the vertex order of that path, take the maximal consecutive
intervals outside $D$ and retain those containing a vertex
outside $Z$. Every vertex of the augmentation outside $D$
is covered there by an edge of $Y\setminus M_0$ of positive
cost. The $w$ part of these costs pays for all $Y$-edges
inside retained intervals. The $f$ part pays for each
$M_0$-edge inside a retained interval, by charging one of
its endpoints. Distinct $M_0$-edges have distinct endpoints,
and $Y$ pays a surcharge at each of the charged vertices.
The two parts of the cost therefore bound the combined
code length of the retained intervals by $c(Y)\le5t$.

Choose a vertex outside $Z$ in each retained interval.
The subpath between consecutive chosen vertices visits
$D_i$ for at least one search $i$, since it passes through
$D$ between intervals. Assign the subpath to one such
search. Its two ends are outside $Z_i$. For each search
and each parity of the subpath's position in the list,
the assigned subpaths are vertex-disjoint. They alternate
against $M_0$, even when the search used $M_1$. Apply
Lemma~\ref{lem:weightedgap} with $R=M_0$, using that
search's weights. The levels are $q=j$ and $p=j-S$ when
$Z_i=X_j$. Since the subpath visits $D_i$, this set is
nonempty and $p\ge0$. There are at most four such lists,
each of size at most $60U_M/S+18$ with its own $U_M$.
There is at most one more retained interval than there are
subpaths, so their number is $O(1+(B+n)/L)$.

Encode the retained intervals as walks, marking the parity
of the $M_0$-edges. At each interval boundary also record the
incident $M_0$-edge, if it exists and its other endpoint is
outside the interval. This uses at most two individual pins
per interval, also covering a singleton interval. Every
changed site of $M_0$ with an endpoint outside $Z$ has that
endpoint in a retained interval, so its edge is pinned
either in the walk or at a boundary.

Any improving cycle surviving all the recorded pins avoids
$Z$ and uses only sites unchanged in $Y$. Hence it is also
$Y$-alternating in $J$. The relative sign of flipping a
cycle depends only on the matched and introduced labels on
the cycle, since the exterior matching contributes a common
factor. Its improving flip from $P$ reverses the sign, so
its flip from $Y$ would reverse the sign too, contradicting
the Pfaffian orientation of $J$. Lemma~\ref{lem:priority}
now makes $P$ the first extension of the recorded pins.
The two searches, the initial pins, and the retained walks
satisfy the claimed record and code-length bounds.
\end{proof}

\subsection{Proof of the main theorem}
\label{sec:dense}

\begin{proof}[Proof of Theorem~\ref{th:dense} and Corollary~\ref{cor:recognition}]
We give the local procedure of Lemma~\ref{lem:sections}. In
this proof, $G$ denotes the residual graph of the current
priority section, $n$ its order, and the order on its edges
is the restricted priority order. Test first for a perfect
matching. If none exists, emit nothing. If there is just one,
emit it. To test uniqueness, delete each edge of a known
perfect matching in turn and look for another perfect
matching. Any different matching would survive at least one
of these deletions.

\paragraph{Orientation-independent preprocessing.}
Run Lemma~\ref{lem:codebook}. Failure certifies that every
orientation of $G$ has both signs. On success put
$d=\lceil\log(2n)\rceil$ and choose an integer
$d\le L\le 2n$. Compute an optimum laminar tree dual for the
returned code lengths by Subsection~\ref{sec:matchingdual}.
Its objective satisfies $W\le8n$. Let $P^*$ be an optimum
perfect matching for these lengths.

For each internal root of this original tree, take the
inclusion-maximal positive branches of original size at
most $L$. They are disjoint for each root. Complementary
slackness with $P^*$ gives one crossing of each such
branch, so prepare the code of Lemma~\ref{cor:sallholes}
on each induced branch of $G$. If any of these tests
fails, the one-contact completion argument of
Subsection~\ref{sec:codes} certifies that every orientation
of $G$ has both signs. Otherwise save the original global
code and the local codes indexed by the root and the
containing branch. Fix tie-breaking in the construction of
all codebooks. These data are computed from the section
and its priorities.

\paragraph{Existence of a short description for the opposite sign.}
The earliest perfect matching in the section is obtained by
testing the empty pin set. We also test each single-edge
pin set. For the existence argument, fix an orientation
with both signs and let $P$ be the earliest matching whose
sign differs from that of the first matching. Every
matching earlier than $P$ has sign opposite to $P$.
By Lemma~\ref{lem:priority}, the improving alternating cycles
meet pairwise. In the rest of the existence argument,
whenever all such cycles are hit by the recorded pins,
these pins already force $P$ as the first extension.

Take the minimal subtree of the original price tree spanning
the leaves of each improving cycle. These subtrees intersect
pairwise and therefore have a common node by the subtree
Helly property. If the common node is a leaf, every improving
cycle contains the vertex represented by that leaf, and pinning
its edge of $P$ suffices. This case is covered by the single-edge
tests. Otherwise root the tree at that internal node. Each
improving cycle has vertices in more than one open branch
at the root, so some edge of the cycle is root-crossing.
Rerooting preserves distances, the objective and the odd
sides of positive cuts by Subsection~\ref{sec:matchingdual}.

Remove the lengths of positive cuts crossed more than once
by $P$ and apply Proposition~\ref{prop:trunk}, followed by
the deletions and shortening in Subsection~\ref{sec:trunk}.
This uses $O(1+n/L)$ pins and
gives an objective $W_1\le3W/2+8n\le20n$. Delete whole
base sites as in that step and enforce retained pins by
forbidding competing labels. Every original improving
cycle avoiding the pins survives this restriction, with
its comparison preserved. The surviving graph has a
perfect base and is partitioned into odd patches of size
at most $L$, each with one base contact. Contract the
zero-length paths joining the patch attachment points
to the old root. If this identifies a singleton patch
with the new root, attach its graph vertex as a separate
leaf on a zero-length edge. This preserves distances and
the objective and gives one rooted branch for each patch.
Each patch lies within an original branch, so every
improving cycle still uses an edge between patches.
Such an edge now crosses the root. The restricted
graph inherits the sign hypothesis because its matchings
lift by keeping the exterior base edges.

Apply Proposition~\ref{prop:gterminals} at the new root
and record its $O(1+n/L)$ further pins. Delete the two
endpoints of each interpatch base pair having a nonneutral
terminal, and suppress each interpatch nonbase label
having a nonneutral stub. These restrictions preserve
every original improvement avoiding all the recorded pins.
A patch either retains its one contact or loses just that
vertex, in which case it becomes even. We continue only
if there is an improving cycle avoiding the recorded pins.

\paragraph{Replacing the prices inside the patches.}
Before the last contact deletion, write $d_i$ for depth
from the common root and put
\[
  r_i=\lambda_i-d_i,\qquad
  p_F=\sum_{i\in F}\lambda_i-\sum_{G'\text{ in branch }F}z_{G'} .
\]
The sum of these budgets is $W_1$, since positive tree
edges are partitioned among the patches. Every interpatch
label $ij$ satisfies $r_i+r_j\ge w_{ij}$ because its tree
path passes through the common root. At a retained interpatch
base pair, both residual prices have magnitude less than
$2L$. Indeed all positive lengths are still crossed
uniquely by the base, so the actual terminal prices are
$r_i$ and $r_j$ by Subsection~\ref{sec:gterminals}. For a retained nonbase
label, one endpoint, say $i$, has $|r_i|<2L$ because one of
its split-terminal prices is $-r_i$. Then
$w_{ij}-r_i\le6L$, since the original lengths are at most
$3+d\le4L$. It follows that the demands
$q_i=\min(r_i,6L)$ at the surviving vertices pay the length
of every retained interpatch label, including each base pair.

An unchanged patch uses budget $p_F$, with $q_c\ge-2L$ at
its base contact. For a patch losing its contact $c$, use
budget $p_F-r_c$. The old-price inequality of
Subsection~\ref{sec:sreset} gives the first budget, and
counting $c$ as an extra hole at its full old residual
price gives the second. These budgets sum to at most
$W_1$, since the deleted contacts occur in interpatch
base pairs with nonnegative residual sum.

For a nonsingleton patch $F$ before contact deletion, let
$F^+$ be the original leaf set below its entering edge.
That edge was positive in the original tree and had
$|F^+|\le L$, so $F^+$ lies in a maximal small positive
branch $F_0$ whose code was precomputed at the chosen
original root. All earlier deletions from $F^+$ were whole
original base pairs inside it, since its unique original
base crossing survived. A matching on $F$ with at most
three holes therefore extends over $F^+$ by restoring those
pairs. If $c$ was deleted, a matching on $F-c$ with at most
two holes extends over $F^+$ in the same way, leaving $c$
as one extra hole. The original optimum matching $P^*$
crosses $F^+$ and $F_0$ once each, so its restriction to
$F_0\setminus F^+$ leaves at most two holes. Adding that
restriction produces a matching on $F_0$ with at most
five holes. The local code bound applies to this extended
matching in the original graph. A singleton patch has no
internal edge to encode.

On internal labels use the shorter length of the original
global and local codes before adding a selection bit. Keep
the global code elsewhere. The patch extension argument
supplies the hypotheses of Lemma~\ref{lem:sreset} and
Corollary~\ref{cor:sreseteven} with $K=6$ and $A=15$.
An empty patch can be discarded because its budget is
nonnegative by \eqref{eq:patch-budget} for the empty
matching. Combining the new
trees at their common root gives depth at most $56L$,
price magnitudes at most $126L$, and objective at most
$W_1\le20n$. The residual-price guarantees keep
interpatch labels feasible. Prepend the code-selection
bit at each step and increase each vertex price by $1/2$
to pay for it, as in Subsection~\ref{sec:sreset}. The
objective is then at most $21n$.

Apply Proposition~\ref{prop:flatwalk} on the surviving graph
with its positive integer code lengths, scale parameter
$32L$, and $B=21n$. The depth and price bounds fit its
hypotheses, and every earlier matching of the restricted
graph lifts to an earlier one of opposite sign. Together
with the earlier pins this gives $O(1+n/L)$ individual
labels and walk headers, and a total of $O(L)$ bits for
walk edges. Every original improving cycle avoiding all
the recorded pins would survive both terminal restrictions,
the deep-site exclusion and the final pins. This contradicts
Proposition~\ref{prop:flatwalk}. Thus the earliest extension
of the recorded physical pins in the original section is
$P$, by Lemma~\ref{lem:priority}.

\paragraph{Decoder and running time.}
For each precomputed root, enumerate binary strings up to
the length bound in Appendix~\ref{sec:cutoff}. Enumeration
uses the precomputed codebooks and the original section.
The price replacement and the searches establish the
existence of the required strings. Use a tag bit
to distinguish an individual pin, recorded by its two
endpoints, from a walk. A walk header gives its starting
vertex, number of steps and the parity of steps to pin.
Each vertex index or step count uses $d$ bits. A step reads
a selection bit and then one codeword in the indicated
book at the current vertex. For the local choice, the
decoder uses the precomputed maximal small branch for this
root containing that vertex, and rejects the string if no
such branch exists. It advances to the other endpoint of
the decoded edge. The tag and parity together
with the index fields use at most $3d$ bits per record.

Decode in the original simple section, where the two
endpoints identify a pin label. The walk can be decoded
using the precomputed books even though the restrictions
and smaller patches in the existence argument are
unknown. Reject malformed records and infeasible pin sets.
For each remaining string emit the first perfect extension
of its pins by the weighted matching test in
Subsection~\ref{sec:sections}. In addition emit the results
of the empty and single-edge pin tests. By the existence
argument the emitted stream contains the first occurrence
of every attained sign for every orientation. Every emitted
matching is a perfect matching of the section, so extra
descriptions cannot interfere with this guarantee.

The tree and codebooks have polynomial size. Each string
takes polynomial bit time to decode and test, and the
enumeration streams the matchings through the basis of
Lemma~\ref{lem:basis} in polynomial space. The length bound
is $O((1+n/L)d+L)$. With $L=\lceil\sqrt{nd}\rceil$ we have
$d\le L\le 2n$ and $(1+n/L)d+L=O(\sqrt{nd})$. Enumerating
over all roots and all strings up to this length gives
$2^{O(\sqrt{n\log(2n)})}$ bit time for the local procedure.
The bound for a section of smaller order is bounded by
the same expression for the whole input. Lemma~\ref{lem:sections}
adds only polynomial overhead and gives the simultaneous
list of Theorem~\ref{th:dense}. The sign equations of
Section~\ref{sec:prelim} then give Corollary~\ref{cor:recognition}.
\end{proof}

For recognition on a loopless multigraph, coalesce each
parallel class. A Pfaffian orientation restricts to one on
any choice of representatives, and a Pfaffian orientation
of the coalesced graph lifts by orienting all copies alike.
For verification, test whether each parallel class is live
by deleting its two endpoints and testing for a perfect
matching. If a live class contains edges with opposite
directions, swapping those two labels in a perfect
matching reverses its sign. Otherwise every perfect
matching of the coalesced graph has the same term sign as
all its labelled lifts. The simple-graph algorithm
therefore gives the corresponding decisions, with an
additional polynomial factor in the multigraph input size.

\appendix
\section{A constant pin bound in bipartite graphs}
\label{sec:geombippriority}

A matching-covered graph is connected, has a perfect matching,
and every edge belongs to a perfect matching. A tight cut is
crossed exactly once by every perfect matching and is nontrivial if both shores
have more than one vertex. A brace is a bipartite matching-covered
graph with no nontrivial tight cut. A simple brace on at least
six vertices is two-extendible: every pair of disjoint edges
extends to a perfect matching \cite{LP,rst}. A cycle is
\emph{conformal} if deleting its vertices leaves a perfect
matching.

The priority order may prefer either presence or absence at
each edge. A pin fixes a specified base edge. We call a
nonbase label a \emph{wire} and give it the induced priority
and improving status of Subsection~\ref{sec:signpriority}: use the
earliest coordinate among the wire itself and the two base
edges at its endpoints. The earliest introduced wire decides
the comparison to the base, and ties in induced priority have
the same status. Deleting forbidden wires restricts this
order to the remaining labels.

\begin{theorem}\label{th:geombippriority}
Let $H$ be a bipartite graph with a perfect matching and a
Pfaffian orientation. Delete $h$ vertices, and let $N$ be a
perfect matching of the remaining graph with an arbitrary
priority order. Suppose every perfect matching earlier than
$N$ has term sign opposite to $N$. Then $O((h+1)^3)$ pins on
$N$ meet all improving alternating cycles. The graph $H$
may contain edges that are absent from all its perfect
matchings and become usable after the deletion.
\end{theorem}

\begin{corollary}\label{cor:geombippriority}
On any bipartite graph with both signs, the first matching $N$ of
sign opposite to the first matching in the order is forced as the
earliest extension of a constant number of its edges.
\end{corollary}
\begin{proof}
If there is no improving cycle, the empty set suffices by
Lemma~\ref{lem:priority}. Otherwise take the earliest wire
$e$ that is the first introduced wire of an improving cycle
and forbid all earlier wires. Every improving cycle remains.
Every perfect matching containing $e$ in this restriction
is earlier than $N$, so it has the same sign as the first
matching in the original order. Deleting the endpoints of
$e$ gives a matchable graph $H$ with a Pfaffian orientation,
since adjoining $e$ multiplies the signs of all perfect
matchings of $H$ by one common factor.

Pin the at most two edges of $N$ at the endpoints of $e$.
Delete their other endpoints from $H$, when present. The
remaining restriction of $N$ is perfect and inherits the
priority and sign hypothesis by lifting with the pinned
edges. All improving cycles surviving the initial pins
lie in this graph. Apply Theorem~\ref{th:geombippriority}
with at most two deleted vertices and use
Lemma~\ref{lem:priority} to conclude. The proof also applies
to a general input for which this cofactor $H$ is bipartite.
\end{proof}

\paragraph{A planar pin bound.}
Let $R$ be a plane bipartite graph with a perfect matching $P$
and an even number $d$ of marked points off the drawing.
Call a simple alternating cycle odd if one side contains an
odd number of the marked points. This definition is independent
of the side. Let $A$ be a set of at most four vertices contained
in a connected set $K$ in the sphere. Assume every alternating
cycle avoiding $A$ is disjoint from $K$. Suppose there is a
perfect matching $Q$ such that any perfect matching agreeing
with $Q$ at all vertices of $A$ has no odd alternating cycle
avoiding $A$. Then at most $4+8d^3$ edges of $P$ meet all odd
$P$-alternating cycles.

\begin{proof}
If $d=0$, there are no odd cycles. If $A=\varnothing$, the
hypothesis at $Q$ applies to $P$ directly. Otherwise first
pin the edges of $P$ incident with $A$. Orient the edges of
$P$ from white to black and the other edges from black to
white, for this proof only. A nonnegative integral circulation
with all arc values at most one is a union of vertex-disjoint
directed cycles: at every vertex one of the entering and
leaving sides has only the single matched edge. Each directed
cycle alternates against $P$, and flipping these cycles
gives the perfect matching represented by the circulation.

\textit{Bounding a packing.}
Consider vertex-disjoint odd directed cycles avoiding $A$.
Choose infinity off the drawing and the marked points,
in a neighborhood of a vertex of $A$ disjoint from the
packed cycles. Since $K$ is connected and disjoint from
each cycle, it is on the same side as infinity for each.
Assign each cycle an interior marked
point and its clockwise or counterclockwise direction.
If there are more than $8d$ cycles, at least five have the
same assigned point and the same direction. Their disjoint
boundaries and common interior point make them nested.
Call them $C_1,\ldots,C_5$ from outermost to innermost.

Keep the cycles of $P\triangle Q$ meeting $A$. Their
circulation defines an integer face potential $f$ by
summing the indicators of their interiors, with sign
chosen so that the left-face value minus the right-face
value across each arc is its circulation. There are at most
$|A|\le4$ such cycles, so $\max f-\min f\le4$. The
matching represented by $f$ agrees with $Q$ at $A$.
Let $g$ be the potential for $C_1,\ldots,C_4$. If all
four indicator signs are positive, take its value outside
$C_1$ to be $\min f$ and replace $f$ by $\max(f,g)$
pointwise. If they are negative, take the exterior value
to be $\max f$ and use $\min(f,g)$. Both operations preserve
the inequalities
\[
            0\le f(\text{left})-f(\text{right})\le1
\]
across every arc, because they preserve the two pointwise
inequalities comparing the left value to the right value and
to the right value plus one. The resulting integer
differences telescope around each vertex, so they define a
circulation. This potential agrees with $f$ around every
vertex of $A$, which is exterior to $C_1$. Inside $C_4$ it
is constant, since there $g$ equals the exterior value
shifted by four in the chosen direction. It therefore
gives a matching agreeing with $Q$ at $A$ and retaining the
edges of $P$ along $C_5$. The odd cycle $C_5$ is alternating
for that matching, a contradiction. Thus every packing
has size at most $8d$.

\textit{From the packing bound to pins.}
Delete $A$ and its mates in $P$, leaving a perfect
matching on the remaining graph. In its directed drawing,
put a zero-cost arc between faces across every primal arc,
from right to left. For faces incident with a common
vertex, put unit-cost arcs in both directions and record
a witnessing vertex for each. The face distances are
finite, since adjacent faces are connected by these
unit arcs. Put $q=8d$. Make a digraph whose vertices are
the marked points, with an arc between two points in a
given direction if the face distance in that direction
is at most $q$.

Every strong component of this digraph has even order.
Otherwise a prefix of a reverse topological ordering
of the components has odd order and no outgoing arc.
Take this set of points as sources in the face graph.
The faces within distances $i=0,\ldots,q$ contain exactly
the same odd set of points. For each $i$, every boundary
edge has the included faces on its left, by the zero-cost
arcs. The boundary arcs balance at every vertex, by
following the cyclic order of incident faces, and thus
decompose into simple directed cycles. At least one of
these cycles is odd. Indeed the sum modulo two of their
interior indicators has the same differences across
edges as the face-set indicator. The two indicators
therefore differ by a constant, which contributes zero
on the even set of all marked points. A boundary vertex
at level $i$ has incident faces at distances both at
most $i$ and greater than $i$. Since any two such
distances differ by at most one, a vertex can belong to
only one level boundary. These boundaries would give
$q+1$ disjoint odd cycles, contrary to the packing bound.

Pair the marked points within each even strong component.
For each pair take a face path in each direction, of cost
at most $(d-1)q$ per direction by concatenating the
paths along a simple route in the point digraph. Record
the vertices witnessing the unit steps and pin their
edges of $P$. An odd cycle separates some paired points,
so one of their two face paths goes from the left of
the cycle to its right. A zero-cost arc cannot cross the
cycle in this direction, so the path uses a unit step
at a vertex on the cycle. Its pinned edge of $P$ meets
the cycle. Including the first pins at $A$, this costs
at most $4+d(d-1)q\le4+8d^3$ pins.
\end{proof}

\paragraph{Reducing to a brace.}
We prove Theorem~\ref{th:geombippriority}. By
Lemma~\ref{lem:priority}, the improving cycles intersect
pairwise. If the family becomes empty at any step, the pins
already chosen suffice.

Contract a perfect matching of the full graph $H$ and
direct each remaining label from the pair at its black
endpoint to the pair at its white endpoint. Take the strong
components of this auxiliary digraph in topological order
and expand their pairs, retaining the given orientation.
Each resulting block is a matching-covered factor.
Indeed each internal nonbase label belongs to a directed
cycle and thus to a perfect matching of its block. Every
edge of a prefix cut goes from a black vertex of the prefix
to a white vertex of its complement. Before deletion each
prefix is balanced. Hence every punctured perfect matching
has the same number of crossings, equal to the number of
deleted white vertices of the prefix minus the number of
deleted black vertices there.

Each improving cycle defines the interval from its first
to its last block. The intervals intersect pairwise and
have a common block index. Pin the crossings of $N$
immediately before and after this block. The first cut
uses at most as many crossings as white vertices deleted
strictly before the block. By total color balance, the
second uses at most as many as black vertices deleted
strictly after it. This uses at most $h$ pins. An improving
cycle avoiding the pins cannot cross either cut, since
the crossing count is fixed and a change would remove a
pinned crossing. Its interval contains the common index,
so it stays in the selected block. Fix the exterior of
$N$ there, including the crossing edges. The occupied
endpoints in the block are now additional holes. The
same two bounds charge these holes to original holes
outside the block, so there are at most $h$ holes in
total. The full block has a Pfaffian orientation by
completion with the reference matching outside it.
Every earlier matching in the punctured block lifts
with the fixed exterior and has the required opposite sign.

Use the tight-cut decomposition of the full matching-covered
bipartite block \cite{LP}. The factors are braces, allowing
parallel labels and the two-vertex case. They form a tree.
Each original vertex is owned by the factor in which it
remains uncontracted. At a factor, its vertices represent
its owned singletons and the shores in the incident tree
branches. This description follows by splitting a factor
at each tight cut, assigning each old vertex to its shore
and joining the two new contraction vertices by a tree
edge between the new factors. For each improving cycle,
take the minimal subtree spanning the owners of its
vertices. Two intersecting cycles have an owner in
common. The subtree Helly property gives a common factor
for all these subtrees. Work at that factor. A cycle wholly
inside one of its represented shores would have its entire
subtree in the corresponding tree branch.

Write $B_i$ for the groups represented by the vertices
of this factor. In a nonsingleton group the two color
classes differ in size by one, since every perfect
matching of the full block has exactly one contact at
the tight cut. Each external label has its endpoint on
the majority shore in the group: a perfect matching
using that label crosses the cut once, so its endpoint
must have the majority color. At a singleton the same
statement follows directly. Consequently every punctured
perfect matching has the same number $t_i$ of contacts
at $B_i$, given by its residual color imbalance, with
$t_i\le1+h_i$ when the group has $h_i$ holes.

Pin all contacts of $N$ at groups with holes. There
are at most $h$ such groups and $\sum_i h_i\le h$,
so at most $2h$ pins are needed. Freeze the fillings
in these groups and in the groups at the other ends of
the pinned contacts. A group of the second type without
holes has exactly one contact, which is already pinned.
In every frozen group the contacts are therefore fixed.
A surviving cycle cannot cross a frozen group boundary,
and it cannot be wholly inside that group by the choice
of factor. At most $3h$ factor vertices are frozen.

An unfrozen group has exactly one contact in every
remaining perfect matching. For a fixed contact label,
all internal fillings have the same relative sign: the
label is live in the full block, and its perfect matching
supplies an exterior completion. To sign a torso label,
absorb the sign of the endpoint permutation and the sign
of the internal filling at each of its two ends into the
sign of its physical label. In the vertex permutation
formula this places both contact endpoints before the
even remainders of their groups. Moving those even
remainders past other blocks creates no sign. The result
is a Pfaffian orientation on the full torso, since each
of its perfect matchings lifts by independently filling
the groups at its contacts. After the frozen vertices
are omitted, the same calculation gives preservation of
relative signs with the fixed exterior.

For each admissible contact label use the earliest
internal filling in its group, comparing the original
edge coordinates restricted to that group. The base filling is already
earliest at a base contact, since changing only the filling
would preserve sign. For a nonbase torso label, collect
the physical introduced labels in its contact and its
chosen fillings at the two ends. Give it the earliest
priority and corresponding status of these introduced
labels in the induced physical order of
Subsection~\ref{sec:signpriority}. Break ties arbitrarily, since
they have the same status, and place base labels last.
For any torso matching the union of these lists is
exactly the set of introduced labels of its lift,
because a group whose contact is unchanged keeps the
base filling. Thus an earlier torso matching lifts to
an earlier physical matching of opposite sign. Conversely,
an earlier physical matching respecting the frozen
portions projects to an earlier torso matching, since
replacing its fillings by the earliest ones can only
advance their combined order. A pin on a torso base
label is a pin on its physical contact. Therefore it
suffices to prove the pin bound on a Pfaffian brace
with $h'\le3h$ holes. If its improving cycles are all
hit, any surviving physical flip would give an earlier
torso matching respecting the pins, contrary to
Lemma~\ref{lem:priority}.

\paragraph{Choosing a planar center.}
Apply the Pfaffian brace decomposition
\cite[Theorem 6.8]{rst} to the simple graph obtained by coalescing
parallel labels. Every live parallel label has the same direction
as its representative, since exchanging labels in a perfect
matching preserves its sign in the full brace. If this is a
two-vertex brace or the Heawood graph, pin the whole punctured
base, using at most seven pins. Otherwise the decomposition
uses planar braces and trisums.

We use the following tree form of the trisum expression.
Its bags are the planar braces and junction bags consisting
of a single square. The adhesion of two adjacent bags is a
square, and the bags containing each vertex form a connected
subtree. To see this, a square in a Pfaffian brace has no third
common neighbor of two opposite corners. Otherwise the three
squares on those two vertices and three common neighbors are
all conformal, by two-extendibility. Each must have an odd
number of edges directed from black to white, by comparing
the two alternating pairings with the same exterior
completion. The three equations sum to a contradiction
modulo two because each label appears twice.
A square using private vertices of two summands of a trisum
would therefore be impossible: these two vertices would lie
opposite each other, with the other two vertices opposite
corners of the summing square. In one summand its private
vertex would be a third common neighbor. Thus any square
needed for a subsequent join lies in at least one summand.
Inductively join the three piece trees to a new square
junction, attaching to a bag containing the summing square
in each piece. This preserves connected occurrences of each
vertex. A junction is itself a planar bag and may serve as
the center below.

Restore the full adhesion squares. The simple union of the
restored pieces is Pfaffian by the conformal $4$-sum rule
\cite[Section 6]{rst}, applied by induction to the trisum
expression with the adhesion edges retained. Conformality
at each join follows from matchings off the square in its
pieces. More explicitly, on either side of an adhesion in
the bag tree one can match all vertices off that adhesion.
For a brace bag adjacent to the adhesion, use a matching
off the square, which exists by two-extendibility or is
empty when the bag is a square. At a junction bag all four
vertices are on the square. In either case extend by the
matchings off the adhesions in the subtrees farther away.
Their private vertices are disjoint by connected occurrences
in the tree. For each original physical label choose one
bag containing it. Each other copy of a square edge, and
each restored edge absent from the original brace, is
artificial. Keeping the copies as distinct labels preserves
a Pfaffian orientation if parallel labels have the same
direction.

The Pfaffian orientation of the restored graph can be chosen
to extend the prescribed orientation. In a connected
matching-covered bipartite graph any two Pfaffian orientations
differ by vertex switches. To verify this, first switch for
agreement on a fixed perfect matching. On contracting that
matching, the differences of the remaining directions sum
to zero modulo two on each directed cycle, by comparing
its alternating flip in both orientations. Strong
connectivity then gives vertex potentials: the sum along
a path from a fixed vertex is independent of the path,
as one sees by appending a directed return path. Switch
both ends of each matched pair according to these potentials.
The restriction of a Pfaffian orientation of the restored
graph to the original brace is Pfaffian, so this argument
gives the required extension. The induced orientation on
each full bag is Pfaffian by completion off its incident
adhesions. In the central bag we can use vertex switches
to make it agree with a plane Kasteleyn orientation
\cite{kas,rst}. Such switches preserve relative signs, including after deletion
of vertices, since the factor of a switch is common to
all matchings of the same vertex set.

For each improving cycle, take the union of the occurrence
subtrees of its vertices. This is connected since adjacent
vertices occur together in a bag. The unions intersect
pairwise, so by the subtree Helly property they have a
common bag, possibly a square junction. Every improving
cycle meets a vertex of this center. At each branch
incident to the center with a hole off its adhesion, pin
the base edges incident with its adhesion vertices where
present. Freeze its base filling. A surviving cycle
cannot alter that filling: it would have to use a vertex
of the adhesion, since it meets the center, and the
matched edge there is fixed. The number of such branches
is at most the number of holes outside the center, so
at most $4h'$ pins suffice. Delete the holes of the
center and the center vertices covered by the frozen
fillings. Write $d$ for the number of deleted center
vertices. If the center itself has $h_c$ holes, then
$d\le h_c+4(h'-h_c)\le4h'$.

If improving cycles still survive, take the earliest wire
$w$ that is the first introduced wire of one of them, in
the induced order of Subsection~\ref{sec:signpriority}. Prohibit
all earlier wires. As in the cofactor argument, every
surviving cycle is retained and every remaining matching
using $w$ is earlier than the base. In particular a
matching using $w$ exists, and each such matching has
sign opposite to the base.

\paragraph{Exact costs and signs in the planar center.}
Give cost one to artificial labels and prohibited
physical labels, and zero to the other labels. Include
in the prohibitions every competing label at an endpoint
of a retained pin. The frozen parts are already fixed.
Thus the base has cost zero, and any zero-cost matching
uses only the surviving physical labels and respects the
pins.

For each unfrozen branch, label its adhesion ports $1,2,3,4$
in cyclic order. The branch has no private holes. For a
set $T$ of ports let $c_T$ be the least cost of matching
its private vertices together with $T$, allowing all the
restored labels and computing the costs before removing any
unavailable ports. The private vertices are balanced by
the matching off the adhesion, so the possible states
are the empty set, pairs of opposite colors (the four
square sides), and the full set. Each has finite cost
by taking a matching off the adhesion and matching $T$
in the restored square.

The state costs obey the identity
\[
 c_\varnothing+c_{1234}
   =\min(c_{12}+c_{34},c_{14}+c_{23}).
\]
For the signed Pfaffian identity, put the four ports first
in cyclic order and weight each label by $z$ to its cost.
The two opposite-corner deletions give zero by color
imbalance. Within each feasible state all term signs
agree, by completing the remaining ports in the restored
square and completing the exterior off the adhesion.
The signs of the products in the two surviving terms and
on the left agree. Indeed, in each state take as a reference
the fixed matching off the adhesion and the appropriate
square edges. The two complete square pairings, $(12,34)$
and $(14,23)$, have the same sign in cyclic order, and
the off-square sign occurs twice in each product. Hence
the identity on these products is a sum without
cancellation after taking their common sign out. The
least powers of $z$ give the displayed cost identity.

In the planar center represent each branch by four virtual
labels along its square sides, with cost $c_{ij}-c_\varnothing$
on $ij$. Keep the center's ordinary labels, and remove
the unavailable center vertices. A state with two ports
uses the corresponding label. For the full state use
a minimizing pair of sides. The cost identity supplies
the exact filling cost of every feasible state after
adding back $c_\varnothing$. Different branches have
disjoint private vertices, and the bag matching assigns
each available port to at most one branch. Thus these
state representations work simultaneously even when
adhesion squares overlap.

For any zero-cost physical matching, project its center
edges and represent each occupied port set by a minimizing
choice of virtual labels. After adding the fixed sum of
the $c_\varnothing$ values, its projected cost is at most
zero. Conversely any bag matching has a lift by minimum
branch fillings, of physical cost at most its projected
cost plus that sum. All physical costs are nonnegative.
Since the base attains zero, the minimum projected cost
plus the fixed sum is zero. Every minimum bag matching
lifts to a zero-cost physical matching, and every
zero-cost physical matching projects to a minimum bag
matching. A full-state representation of strictly larger
cost could not be used in a minimum bag matching.

Draw each virtual label as a parallel copy of its restored
square side and use that side's direction. In any branch
state a filling has the same term sign as its square
representation together with a fixed matching off the
square. This follows by the same completion on the missing
ports used for the cost identity. Putting the center
vertices first in the vertex permutation, the branch
matchings on their private vertices contribute a common
factor, since those vertex sets are even. The fixed frozen
portions contribute a common factor as well. This proves
that projecting or lifting as above preserves relative signs.

Let $R$ be the plane graph formed by the labels occurring
in some minimum bag matching. Every perfect matching of
$R$ is minimum: each of its edges is tight in an optimal
bipartite assignment dual, since the edge occurs in an
optimum. The number $d$ of removed center vertices is
even because the full center and the remaining center
have perfect matchings.

In this drawing, flipping an alternating cycle changes the
sign exactly when the cycle encloses an odd number of the
$d$ removed vertices. For this assertion, place the
parallel copies in thin strips along their sides in the
full bag before deletion. They create digons with one
clockwise edge and preserve the odd clockwise count on
the old bounded faces. Sum the clockwise counts on the
faces inside the cycle. Each edge strictly inside,
including an edge counted twice on a face boundary,
contributes one to this sum. Euler's formula in the disk
bounded by the cycle gives that its clockwise count is
one plus the number of interior vertices, modulo two.
In cyclic vertex order, the ratio of term signs for the two
alternating pairings is minus the product of the signs of
the cycle labels read along the traversal. The minus sign
comes from the wraparound edge. Since the cycle has even
length, the ratio is $+1$ exactly when the clockwise
count is odd. All remaining interior vertices
are matched internally, since the cycle's vertices are
matched along the cycle and planarity prevents an edge
from crossing it. Their number is even, so the sign
change is exactly the parity of the removed interior
vertices. Mark these vertices at their original locations.

\paragraph{Returning the planar pins to the brace.}
Project the base to $P$ in $R$, and project a zero-cost
matching using $w$ to $Q$. If $w$ is a physical center
label, let $A$ be its endpoints and let $K$ be the arc of
this label. Otherwise $w$ belongs to an unfrozen branch.
Let $A$ consist of its available ports and let $K$ be its
full adhesion square, drawn at the original center
positions, including any removed ports. In either case
$|A|\le4$. The embedding of the bag and the thin strips
for parallel copies guarantee that a cycle avoiding $A$
misses $K$. In particular it cannot meet a removed port.

Every perfect matching of $R$ agreeing with $Q$ at $A$
lifts to a zero-cost physical matching using $w$. For an
ordinary label this is forced directly. For a branch
label, agreement fixes the branch state and the chosen
representation there, so its filling from the physical
matching underlying $Q$ can be reused. Thus all these
lifts have sign opposite to the base, and by sign
preservation the corresponding bag matchings have the
same sign. An odd alternating flip avoiding $A$ would
give another such matching of opposite sign in $R$.
This verifies the hypothesis at $Q$ in the planar pin
bound.

An ordinary pin from that bound is already a physical
base label. For a virtual pin, record the physical base
edges at all available ports of its branch. These pins
fix exactly which ports the branch uses. In a projection
of any physical matching respecting them, choose the
same minimizing representation for that state as in $P$.
These choices are compatible since the occupied port
sets of distinct branches are disjoint. If an improving
cycle survived the physical pins, its flipped matching
would project with these choices to a matching respecting
the planar pins and having sign opposite to $P$. Its
symmetric difference with $P$ would contain an odd
alternating cycle avoiding the pins, contrary to the
planar bound.

The planar pins use at most $4(4+8d^3)$ physical labels.
The earlier pins number at most $h+2h+4h'$, with
$d\le4h'\le12h$. This proves Theorem~\ref{th:geombippriority}.

\subsection{Projecting a family of alternating cycles}
\begin{lemma}\label{lem:oddpriority}
Let $M$ be a perfect matching on the covered vertices of
an arbitrarily oriented graph, with a strict lexicographic
edge order and preferred statuses. Suppose all earlier
matchings have sign opposite to $M$. Some edges of $M$
may already be pinned. Consider a region consisting of
disjoint odd groups $Q_x$ and a set $H$ of single vertices,
with one member of $H$ per group. The base matching covers
this region internally, using one contact from each $Q_x$
to a distinct member of $H$ and matching the rest of each
group internally.

Consider any family of improving cycles in the region
avoiding the pins, such that after each flip the matching
still has this form. Then at most
\[
           \max_x (|Q_x|-1)/2+O(1)
\]
additional pins hit the family. If no improving cycle
avoiding the pins is internal to a single group, a constant
number suffices, independent of the group sizes.
No condition is needed on the signs of the different
fillings of a group.
\end{lemma}

\begin{proof}
The empty family needs no pins. If some improving cycle
avoiding the pins is internal to one group, pin its
base edges. Every improving cycle meets it by
Lemma~\ref{lem:priority}; an intersecting alternating
cycle uses the same base edge at a shared vertex.
This uses at most $(|Q_x|-1)/2$ pins for that group.

Otherwise use the bipartite multigraph on groups and $H$
with a distinct label for each possible physical contact.
A pinned contact fixes both its group and its singleton
in the projected matching. Discard all competitors at
those projected endpoints. For the other retained labels,
require an internal filling at the group's contact vertex
that respects the internal pins. These requirements suffice
for a lift, because a projected matching chooses one
contact per group and singleton and the groups are disjoint.
For each retained label use the earliest internal filling
of its group, obtained in the original restricted order.
At a base contact this is the base filling. Indeed replacing
it by any earlier filling would have an improving difference
cycle internal to the group. Choices at distinct groups
are independent, and the exterior of the region stays fixed.

These choices give an orientation of the projected graph
preserving all relative signs of the chosen lifts. To see
this order the groups in consecutive blocks followed by $H$,
and absorb in each contact sign the permutation moving its
group endpoint first and the sign of the selected internal
filling in the remaining order. Moving the even remainders
past other blocks costs no sign. This yields precisely the
projected matching sign up to the fixed exterior factor.

For priorities, give each physical nonbase edge the earliest
priority among itself and its incident base edges, with
status improving exactly when the corresponding original
change is preferred. Every removed base edge meets an
introduced edge, so the earliest introduced priority decides
the comparison. For each nonbase projected label take the
list of introduced physical edges in its contact and chosen
group filling, relative to $M$. Give it the earliest priority
and corresponding status on that list. Lists are nonempty
because the physical contact is new. Ties agree in status
and may be broken arbitrarily. Put projected base labels
last. For every projected matching the union of its new
labels' lists is exactly the set of introduced edges in
its chosen lift, since all unchanged contacts have their
base fillings. Consequently every earlier projection lifts
to an earlier matching and has sign opposite to the projected
base. Conversely the projection of any cycle flip in the
family is earlier, since minimizing its group fillings can
only advance the comparison.

If there is any earlier projection, all earlier projections
have the common sign opposite to the projected base, so
the projected base is the first matching of its sign.
Apply Corollary~\ref{cor:geombippriority} to pin that base
as the first extension. Each projected pin is a pin on
the actual base contact. An improving cycle preserving
these pins would give an earlier projection preserving
them, which is impossible. If there is no earlier
projection, the family is empty by the priority comparison.
Thus in the no-internal-cycle case at most the constant
$C_0$ of Appendix~\ref{sec:cutoff} is needed.
\end{proof}

\section{Explicit enumeration budget}
\label{sec:cutoff}

Take $C_0=10^6$ for the constant bipartite pin bound. In
Corollary~\ref{cor:geombippriority}, there are at most two
initial pins and at most two holes. The reductions in the
proof of Theorem~\ref{th:geombippriority} then use at most
$2+4+24$ pins before the planar step. Its at most $24$
marked points cost at most $4(4+8\cdot24^3)$ additional
pins, including the conversion from virtual pins. The
total is below $C_0$.

Use $n,L,d=\lceil\log(2n)\rceil$ from Section~\ref{sec:dense}
and put $R=1+n/L$. The cutoff for the number of bits is the
ceiling of
\[
                 2^{20} L+3d(1900R+6C_0+400)
\]
and the decoder tries all shorter lengths as well.

\paragraph{Counting records.}
The two terminal bounds cost at most $(288+480)n/L+2C_0$
pins. Their respective objectives are at most $12n$ and
$20n$, and each application uses at most $24W/L+C_0$ pins.
Long arms cost at most $n/L$. The deep-site bound costs at
most $80n/L$ by $6k\le6(2\cdot12n+16n)/(3L)$.

In Proposition~\ref{prop:flatwalk}, put $\Lambda=32L$ and
$S=512\Lambda$. The search weight bound, with at most four
holes in the larger graph and $B=21n$, is
$U_M\le85n+336\Lambda$, so $U_M/S\le R$. Each choice of two
interval separators and a confinement step costs at most
$48R+2R+1+C_0$ pins by Lemmas~\ref{lem:choice} and
\ref{lem:geominside}. There are at most four choices in
total. There are also at most four lists of gap paths, each
of size at most $60R+18$ by Lemma~\ref{lem:weightedgap}
with the two holes of $M_0$. Thus the number of retained
intervals is at most $k'=240R+73$.
Besides the localization and search pins above, the record
count includes two initial pins, at most $2k'$ boundary
pins, and at most $k'+1$ walk headers. Their sum is at most
$1769R+6C_0+226$, below the stated record allowance.

\paragraph{Counting bits.}
A single-edge pin uses a tag and two $d$-bit vertex indices.
A walk header uses a tag, two $d$-bit fields and a parity bit.
Both fit in $3d$ bits since $d\ge2$. The first recorded walk
uses at most $14S+84\Lambda$ step bits. In the final
augmentation, the retained intervals together use at most
$5t=5(7S+244\Lambda)$ step bits, counting both parities.
The combined step length is at most
$26392\Lambda<32768\Lambda=2^{20}L$. The list ends at the
end of the string.

\end{document}